\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\newtheorem*{thmA}{Theorem A (Degree threshold)}
\newtheorem*{thmB}{Theorem B (Total edge count without a degree hypothesis)}
\newtheorem*{corBp}{Corollary B' ($2$-DP-colouring of simple hypergraphs)}
\newtheorem*{thmC}{Theorem C (Weighted sparse intersections and auxiliary events)}
\newtheorem*{thmG}{Theorem G (Uniform bounds in $b$ and $r$)}
\newtheorem*{corD}{Corollary D (Counting colourings of $K_n^{(t)}$ avoiding forbidden-word matchings)}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\DP}{\mathrm{DP}}

\title[Sharp Counting and Improved Colouring Bounds for $b$-Simple Hypergraphs]{Sharp Counting and Improved Colouring Bounds for $b$-Simple Hypergraphs and DP-Colouring}

\author{Thomas Shanahan}
\date{28 December 2026}
\thanks{ORCID \href{https://orcid.org/0009-0002-8914-5603}{0009-0002-8914-5603}. Thomas Shanahan directed this research. AI systems assisted with mathematical arguments, drafting, verification programs and error checking. The manuscript has not been peer reviewed. Computational checks cover selected finite instances and identities.}
\hypersetup{pdfauthor={Thomas Shanahan}}
\begin{document}

\begin{abstract}
For each fixed positive integer $b$, we prove degree and edge-count bounds for colouring $m$-uniform hypergraphs whose distinct edges intersect in at most $b$ vertices ($b$-simple hypergraphs). The results count valid assignments avoiding arbitrary matchings of forbidden colour words on the edges---a constraint model encompassing both ordinary hypergraph colouring and hypergraph DP-colouring (correspondence colouring) in the sense of Bernshteyn and Kostochka---and achieve the sharp worst-case exponential fraction $\exp(-(1+o(1))\mu)$, where $\mu$ is the expected number of violated edges under a uniform random assignment.

Our degree theorem (Theorem~A) holds uniformly for all palette sizes $r \ge 2$ and matches the uniformity of earlier degree bounds of Kozik--Shabanov and Akhmejanova--Shabanov while gaining a factor of $\log m$. For $b \ge 2$, however, when $r^{b-1}/(m\log m) \to \infty$ (in particular when $r^{b-1} \ge m(\log m)^2$), the counting bound under the degree hypothesis already follows directly from the asymmetric Lov\'asz Local Lemma without using $b$-simplicity, and for existence the symmetric local lemma dominates once $r^{b-1} \ge (e/2)m\log m$; thus the new content of Theorem~A is the regime $r^{b-1} = O(m\log m)$ when $b \ge 2$, and every $r \ge 2$ when $b = 1$ (for $r = 2$ the order was already known from an unrefereed manuscript of Lidia L\'opez Sanz, and the constant is doubled).

Our main edge-count theorem (Theorem~B) requires no maximum-degree hypothesis and establishes, uniformly for fixed $b$ and $2 \le r$ with $\log r \le m/K^{110}$ (where $K = \lceil \log m \rceil$), that
\[
  m^*_{r,b}(m) \;\ge\; m^*_{\DP}(m,r,b) \;\ge\; (1 - 4\eta)\big(r^{m-1}\log m\big)^{1+1/b},
  \qquad \eta = \frac{400\log K}{\log m},
\]
where $m^*_{r,b}(m)$ and $m^*_{\DP}(m,r,b)$ denote the minimum numbers of edges in a $b$-simple $m$-uniform hypergraph that fails to be $r$-colourable and $r$-DP-colourable, respectively. For fixed $r$ and $b$, this improves the previously published $b$-simple lower bounds by a factor of order $(\log m)^{1+1/b}$; for $b = 1$ and $r = 2$ that order was already obtained in the manuscript of L\'opez Sanz, and the gain here is in the leading constant, from $1/128$ to $1/4$. For $2$-DP-colouring of simple ($1$-simple) hypergraphs it yields $m^*_{\DP}(m,2,1) \ge (\frac{1}{4}-o(1))4^m(\log m)^2$, improving the previously recorded $m^{-3}4^m$ order of Bernshteyn and Kostochka.

We further prove a uniform growing-$b$ extension (Theorem~G): the degree counting bound extends uniformly to all $b \ge 1$ and $r \ge 2$ with an absolute threshold $m_0$ (with the large-$b$ regime $b - 1 - \log_2(m\log m) \to \infty$ again governed by the asymmetric local lemma), while the substantive growing-$b$ edge-count theorem holds uniformly throughout $1 \le b \le m^{1/3}/K^{50}$ and $\log r \le m/(b^3 K^{110})$. Finally, we establish a multicolour counting theorem for hypergraphs with sparse weighted intersections and product-measurable auxiliary bad events (Theorem~C), and deduce a sharp-exponent counting bound for arbitrary matchings of forbidden words on $k$-cliques of complete $t$-uniform hypergraphs together with its Ramsey corollary (Corollary~D).

The proofs combine random two-element lists, geometric and cyclic exclusions, a weighted local lemma for nonnegative sums, two degree-tier masking thresholds, and a self-contained binary completion lemma based on simultaneous offers and reverse-time entropy. All results are purely asymptotic with unoptimized constants.
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:intro}

\subsection{Notation and constraint model}

All logarithms are natural unless a base is indicated. Fix a positive integer $b \ge 1$. A finite family $\mathcal{H}$ of distinct $m$-element subsets (edges) on a finite set of $N$ variables is \emph{$b$-simple} if $|F \cap G| \le b$ for all distinct $F, G \in \mathcal{H}$ (a $1$-simple family is also called \emph{linear} or \emph{simple}). We work on the union of the edges, allowing any additional isolated variables.

Each variable receives a colour in $[r] = \{1,\dots,r\}$, with $r \ge 2$. Attached to each edge $F \in \mathcal{H}$ is a list $\mathcal{C}_F$ of forbidden words on $F$, i.e., functions $w : F \to [r]$. We require $\mathcal{C}_F$ to be a \emph{matching}: any two distinct words in $\mathcal{C}_F$ differ at every coordinate $v \in F$. Equivalently, for each $v \in F$, evaluation at $v$ is injective on $\mathcal{C}_F$, so $|\mathcal{C}_F| \le r$. This model includes:
\begin{itemize}[leftmargin=2em]
  \item \emph{ordinary hypergraph $r$-colouring}, obtained by taking $\mathcal{C}_F$ to consist of the $r$ constant words on each $F$; and
  \item \emph{$r$-DP-colouring (correspondence colouring) of hypergraphs} in the sense of Bernshteyn and Kostochka~\cite{BK19}, where the forbidden maps attached to each edge are pairwise disjoint (because the edges in $\mathcal{H}$ are distinct $m$-sets, each edge carries one matching list).
\end{itemize}

Empty lists $\mathcal{C}_F = \emptyset$ may be omitted without changing the valid assignments or the parameter $\mu$ below. Put
\[
  q = r^{1-m}, \qquad \mu_F = |\mathcal{C}_F|\,r^{-m} \le q, \qquad
  \mu = \sum_{F \in \mathcal{H}} \mu_F, \qquad K = \lceil \log m \rceil .
\]
Write $d_v = |\{F \in \mathcal{H} : v \in F\}|$ for the degree of a variable $v$, and $\Delta_E = \max_{F \in \mathcal{H}} |\{G \in \mathcal{H} \setminus \{F\} : G \cap F \ne \emptyset\}|$ for the maximum edge degree. Denote by $m^*_{r,b}(m)$ the minimum number of edges in a $b$-simple $m$-uniform hypergraph that is not $r$-colourable, and by $m^*_{\DP}(m,r,b)$ the minimum number of edges in a $b$-simple $m$-uniform hypergraph admitting an unsatisfiable system of matching lists of forbidden $r$-colour words (equivalently, failing to be $r$-DP-colourable). Since ordinary $r$-colouring is a special case, $m^*_{r,b}(m) \ge m^*_{\DP}(m,r,b)$.

The counting conclusion throughout this paper is
\begin{equation}\label{eq:C}
  \frac{\#\{\text{assignments in } [r]^N \text{ avoiding all words in } \bigcup_{F \in \mathcal{H}} \mathcal{C}_F\}}{r^N}
  \;\ge\; \exp\!\big(-(1+o(1))\mu\big). \tag{C}
\end{equation}
In each theorem, the $o(1)$ error term tends to $0$ as $m \to \infty$ uniformly in $N$, the hypergraph $\mathcal{H}$, the matching lists $\{\mathcal{C}_F\}$, and the indicated parameter ranges.

\medskip\noindent
\textbf{Sharpness of the constant $1$ in \eqref{eq:C}.}
For any hypergraph $\mathcal{H}$ and fixed list sizes $|\mathcal{C}_F| \le r$, the constant $1$ in the exponent of \eqref{eq:C} cannot be improved over worst-case matching lists of those sizes. Indeed, independently applying a uniformly random permutation of $[r]$ to the colours at every incidence $(v,F)$ preserves the matching property on every edge and yields expected valid fraction $\prod_{F \in \mathcal{H}} (1 - \mu_F) = \exp(-(1+o(1))\mu)$ because $\max_F \mu_F \le 2^{1-m}$ (compare Proposition~1 of Cui, Wan, and Dong~\cite{CWD26}). This sharpness concerns the worst-case matching-list count for fixed list sizes; it is not a sharp colourability threshold, nor need it match the upper bound for the specific choice of constant-word lists.

\subsection{Main theorems}

\begin{thmA}
Define $\alpha_1 = 1$ and $\alpha_b = 1/2$ for $b \ge 2$. For each fixed integer $b \ge 1$, there exists $m_0 = m_0(b)$ such that for all $m \ge m_0$, uniformly over every integer $r \ge 2$, every $N$, every $b$-simple $m$-uniform family $\mathcal{H}$, and all matching lists $\{\mathcal{C}_F\}$, conclusion \eqref{eq:C} holds provided
\begin{equation}\label{eq:A}
  \max_{F \in \mathcal{H}} \frac{1}{m}\sum_{v \in F} d_v
  \;\le\; r^{m-b}\big(\alpha_b \log m - 300\log K\big). \tag{A}
\end{equation}
In particular, the same upper bound on the maximum vertex degree $\max_v d_v$ suffices. Since $\sum_{v \in F} d_v \le m + b\Delta_E$ for every $F \in \mathcal{H}$, every fixed $0 < \varepsilon < \alpha_b$ allows maximum edge degree $\Delta_E \le (\alpha_b - \varepsilon)\frac{m}{b} r^{m-b}\log m$ for sufficiently large $m$.
\end{thmA}

\begin{remark}[Regime of novelty for $b \ge 2$ and large $r$]\label{rem:noveltyA}
Under hypothesis \eqref{eq:A}, the total probability of bad events meeting a given edge $F$ satisfies
\[
  \kappa \;:=\; \max_{F \in \mathcal{H}} \sum_{G \in \mathcal{H}:\, G \cap F \ne \emptyset} \mu_G
  \;\le\; \max_{F \in \mathcal{H}} q \sum_{v \in F} d_v
  \;\le\; \alpha_b m r^{1-b} \log m .
\]
When $b \ge 2$, this has two immediate consequences:
\begin{enumerate}[leftmargin=2em]
  \item Whenever $r^{b-1}/(m\log m) \to \infty$ (specifically, whenever $r^{b-1} \ge m(\log m)^2$), one has $\kappa \to 0$. The asymmetric Lov\'asz Local Lemma with weights $x_F = (1 + O(\kappa))\mu_F$ (for instance $x_F = (1+2\kappa)\mu_F$ once $\kappa \le 1/4$) then yields $\Prb(\mathrm{valid}) \ge \prod_F (1 - x_F) = \exp(-(1+O(\kappa))\mu)$, which is conclusion \eqref{eq:C} directly---with no $b$-simplicity hypothesis and no two-element list reduction.
  \item For existence alone, the symmetric Lov\'asz Local Lemma already allows maximum vertex degree up to $r^{m-1}/(em)$, which exceeds the degree bound in \eqref{eq:A} once $r^{b-1} \ge (e/2)m\log m$.
\end{enumerate}
Consequently, while Theorem~A holds uniformly for all $r \ge 2$---preserving the $r$-uniformity already present in the degree theorems of Kozik--Shabanov~\cite[Theorem~1]{KS16} and Akhmejanova--Shabanov~\cite[Theorem~1]{AS20}---uniformity in arbitrarily large $r$ is not the novelty for $b \ge 2$. The genuinely new content of Theorem~A is the regime $r^{b-1} = O(m\log m)$ when $b \ge 2$, and \emph{all} $r \ge 2$ when $b = 1$ (where $\kappa \asymp m\log m$ independently of $r$). Note also that for $b = 1$ and $r = 2$, the degree threshold $2^{m-1}\log m$ matches the shattering (algorithmic-barrier) scale of random $m$-uniform hypergraph $2$-colouring~\cite{ACO08}. For fixed $m$ and astronomically large $r$, $\log r$-type gains with $m$-dependent constants are stronger for existence (see Section~\ref{sec:prior}).
\end{remark}

\begin{thmB}
Put
\[
  D = r^{m-1}\log m, \qquad \eta = \frac{400\log K}{\log m}.
\]
For each fixed integer $b \ge 1$, there exists $m_0 = m_0(b)$ such that for all $m \ge m_0$, uniformly over all integers $r \ge 2$ satisfying $\log r \le m/K^{110}$, every $N$, every $b$-simple $m$-uniform family $\mathcal{H}$, and all matching lists $\{\mathcal{C}_F\}$, conclusion \eqref{eq:C} holds provided
\begin{equation}\label{eq:B}
  e_0 = |\mathcal{H}| \;\le\; (1 - 4\eta) D^{1+1/b}
  \;=\; (1 - 4\eta)\big(r^{m-1}\log m\big)^{1+1/b}. \tag{B}
\end{equation}
In particular, for every fixed $b \ge 1$ and uniformly over $2 \le r \le \exp(m/K^{110})$ (hence for every fixed $r \ge 2$),
\[
  m^*_{r,b}(m) \;\ge\; m^*_{\DP}(m,r,b)
  \;\ge\; (1 - 4\eta)\big(r^{m-1}\log m\big)^{1+1/b}.
\]
When $b = 1$ this gives $(1-o(1))r^{2m-2}(\log m)^2$, and for $b = 1, r = 2$ it yields the leading constant $1/4$ in $(\frac{1}{4}-o(1))4^m(\log m)^2$. Section~\ref{sec:boundaries} also gives a weaker existence-only total-size bound without any upper restriction on $r$.
\end{thmB}

Highlighting the $b = 1, r = 2$ matching-list case yields our headline DP-colouring corollary:

\begin{corBp}
For all sufficiently large $m$, every simple ($1$-simple) $m$-uniform hypergraph with at most $(\frac{1}{4} - o(1))4^m(\log m)^2$ edges is $2$-DP-colourable; in fact,
\[
  m^*_{\DP}(m,2,1) \;\ge\; \left(\frac{1}{4} - o(1)\right) 4^m (\log m)^2 ,
\]
and every $2$-fold DP-cover on such a hypergraph admits at least $2^N \exp(-(1+o(1))\mu)$ valid colourings.
\end{corBp}

Prior to this result, the best recorded lower bound on $m^*_{\DP}(m,2,1)$ was of order $m^{-3} 4^m$, obtained by Bernshteyn and Kostochka~\cite[Theorem~1.14]{BK19} by adapting the Erd\H{o}s--Lov\'asz argument~\cite{EL75}. By contrast, Bernshteyn and Kostochka~\cite[Theorem~1.17]{BK19} proved that for \emph{general} (non-simple) $m$-uniform hypergraphs, the minimum number of edges of a non-$2$-DP-colourable hypergraph is at most $(1+o(1))2^{m-1}$ (for odd $m \ge 3$, Potapov~\cite{Pot22} proved that their first-moment lower bound $2^{m-1}$ is attained), confirming that the $b$-simple hypothesis is essential. More generally, bounded-intersection $r$-valued constraint satisfaction problems and matching-word systems were studied by Scheder~\cite{Sch08,Sch10} and Chandrasekaran, Goyal, and Haeupler~\cite{CGH10}, who established the exponent $1 + 1/b$ and matching upper constructions up to polynomial factors in $m$; Theorem~B improves their lower bounds by polynomial factors in $m$ while upgrading existence to the sharp-exponent count \eqref{eq:C}.

\begin{thmC}
Fix constants $c > 0$ and $0 < \rho \le 1$. No $b$-simplicity is assumed. There exists $m_0 = m_0(c,\rho)$ such that for all $m \ge m_0$, uniformly over all integers $r \ge 2$ with $\log r \le m^\rho / K^{110}$, every $N$, every $m$-uniform family $\mathcal{H}$, and all matching lists $\{\mathcal{C}_F\}$, conclusion \eqref{eq:C} holds---with error term depending only on $m, c, \rho$---provided
\begin{equation}\label{eq:S}
  J \;=\; \max_{F \in \mathcal{H}} \sum_{\substack{G \in \mathcal{H} \setminus \{F\} \\ |G \cap F| \ge 2}} r^{-|G \setminus F|}
  \;\le\; \exp(-c m^\rho),
  \qquad
  \max_{F \in \mathcal{H}} \frac{q}{m} \sum_{v \in F} d_v
  \;\le\; \rho \log m - 300\log K. \tag{S}
\end{equation}
Furthermore, for all $m \ge m_0(c,\rho)$, one may add a finite family of product-measurable bad events on the product space of the uniform colour assignment and an independent product of auxiliary random inputs, where each additional event depends functionally only on the coordinates in a specified support of size between $1$ and $m$ (empty supports are disallowed because a sure event of empty support has zero incident mass, while events of probability zero may be discarded; product measurability automatically ensures that every colour section in the auxiliary product is measurable). Under the original independent product law, require that for every single input (colour variable or auxiliary coordinate), the sum of probabilities of all additional events whose support contains that input---its incident mass---is at most $\exp(-2w)$, where $w = \lfloor m^\rho / K^{100} \rfloor$. Then:
\begin{enumerate}[leftmargin=2em]
  \item \emph{(Existence)} There exists a colour assignment and auxiliary realization avoiding all forbidden words and all additional events.
  \item \emph{(Counting)} If in addition the sum of probabilities of all additional events is at most $\mu \exp(-2w)$, then conclusion \eqref{eq:C} holds with numerator equal to the number of colour assignments in $[r]^N$ avoiding all forbidden words and admitting some auxiliary completion that avoids all additional events.
\end{enumerate}
\end{thmC}

The weighted-intersection quantity $J$ in the two-colour setting ($S(\mathcal{H}) = \max_F \sum_{|G\cap F|\ge 2} 2^{-|G\setminus F|}$) was introduced by Q.~Gu~\cite[Proposition~2.1]{Gu26} (unrefereed), who used a constant load together with a weaker quasi-polynomial decay condition $S(\mathcal{H})\exp(C(\log m)^2) \to 0$ (so neither result strictly contains the other, while Theorem~C reaches load $\rho \log m - 300\log K$ and counts valid $r$-colour matching-word assignments).

In Section~\ref{sec:boundaries} we also prove Theorem~G, extending the degree counting theorem uniformly to \emph{all} $b \ge 1$ and $r \ge 2$ with an absolute threshold $m_0$ (and error depending only on $m$), and extending the edge-count theorem uniformly to all $1 \le b \le m^{1/3}/K^{50}$ and $\log r \le m/(b^3 K^{110})$. Section~\ref{sec:ramsey} deduces Corollary~D, a counting bound for matchings of forbidden words on $k$-cliques of complete $t$-uniform hypergraphs together with its Ramsey lower bound $R_r^{(t)}(k) > n$.

\subsection{Prior work and attribution}\label{sec:prior}

\noindent\textbf{Relationship to the L\'opez Sanz sparse-counting framework.}
The binary completion method in Sections~\ref{sec:binary}--\ref{sec:reverse} builds directly upon the public, unrefereed AI-assisted manuscript of Lidia L\'opez Sanz, \emph{Counting colourings with sparse intersections} (\texttt{sparse.tex}, commit \texttt{ad46ffb8f159}, 26~December 2026) and its companion \texttt{cyclic.tex}, hosted in the GitHub repository \texttt{llopez-s/erdos-1029-ramsey} (HEAD \texttt{488b0a5653f1}, 27~December 2026; produced with OpenAI Codex)~\cite{LS26}. To separate prior art from new contributions cleanly:
\begin{itemize}[leftmargin=2em]
  \item For $b = 1$ and $r = 2$, the order of magnitude of the logarithmic gain was already obtained in~\cite{LS26}: Theorem~1 of \texttt{sparse.tex} proves the binary case of Theorem~C with the same overlap sum $J$ at load $(1-\varepsilon)(\rho/2)\log m$, and its Corollary~2 deduces for linear $m$-uniform hypergraphs an edge-degree threshold $(\frac{1}{2}-\delta)m 2^{m-1}\log m$ and an edge-count lower bound $(\frac{1}{128}-o(1))4^m(\log m)^2$. Auxiliary binary forbidden patterns were likewise added in \texttt{cyclic.tex}.
  \item Relative to~\cite{LS26}, the genuinely new contributions of the present paper are: (i)~doubling the load constant in Theorems~A and~C for $b = 1$ ($1/2 \to 1$) and improving the $b = 1, r = 2$ edge-count constant from $1/128$ to $1/4$ (Theorem~B); (ii)~extending all results to arbitrary palette sizes $r \ge 3$; (iii)~handling arbitrary matchings of forbidden words (covering hypergraph DP-colouring and Corollary~B'); (iv)~extending the theory to all intersection bounds $b \ge 2$ via high-pair-degree conflict graphs, sparse-endpoint matchings, and conditioned star caps; (v)~eliminating any maximum-degree hypothesis in Theorem~B via two-tier masking; (vi)~obtaining uniform growing-$b$ bounds (Theorem~G); and (vii)~extending auxiliary bad events in Theorem~C to general product-measurable events.
\end{itemize}

\medskip\noindent\textbf{Classical and recent hypergraph colouring literature.}
The extremal study of $r$-colouring simple and $b$-simple uniform hypergraphs originates with Erd\H{o}s and Lov\'asz~\cite{EL75}, who proved edge-degree threshold $r^{m-1}/4$ and the trimming strategy yielding $m^*_{r,1}(m) \ge c_r r^{2m}/m^3$. Subsequent milestones for fixed $r$ and $b$ include Szab\'o~\cite{Sza90} (vertex degree $2^m m^{-\varepsilon}$ for linear $2$-colouring), Kostochka and Kumbhat~\cite{KK09} (edge degree $m^{1-\varepsilon} r^{m-1}$ and $m^*_{r,b}(m) \ge r^{m(1+1/b)} m^{-\varepsilon(m)}$), Shabanov~\cite{Sha12}, and Kozik~\cite{Koz16}, whose multipass greedy colouring established vertex degree $\Omega(r^{m-b}/\log m)$ and edge count $m^*_{r,b}(m) = \Omega_{r,b}((r^m/\log m)^{1+1/b})$ via the $b$-simple trimming argument that Section~\ref{sec:boundaries} adapts. Uniformly in $r \ge 2$, Kozik and Shabanov~\cite[Theorem~1 and Corollary~11]{KS16} proved edge-degree threshold $c m r^{m-1}$ and $m^*_{r,1}(m) \ge c r^{2m-4}$ for $b = 1$, and Akhmejanova and Shabanov~\cite[Theorem~1 and Corollary~2]{AS20} proved edge-degree threshold $(2e)^{-4} m r^{m-b}$ (for $m > m_0(b)$, uniformly in $r$) and the fixed-parameter lower bound $m^*_{r,b}(m) \ge c(r,b) r^{m(1+1/b)}$ for $b \ge 2$ (equation~(24) of \texttt{arXiv:1909.00448v1}; the equation numbering in the published journal version was not separately verified). For general (non-simple) hypergraphs, see Cherkashin and Kozik~\cite{CK15} and the survey of Raigorodskii and Cherkashin~\cite{RC20}.

Measured against these benchmarks for fixed $r$ and $b$:
\begin{itemize}[leftmargin=2em]
  \item Theorem~A gains a factor of $\log m$ over~\cite[Theorem~1]{KS16} and~\cite[Theorem~1]{AS20} (and $\log^2 m$ in vertex-degree form over~\cite[Theorem~4]{Koz16}), in the non-LLL regime $r^{b-1} = O(m\log m)$ for $b \ge 2$ and for all $r \ge 2$ when $b = 1$.
  \item Theorem~B gains a factor of order $(\log m)^{1+1/b}$ over Corollary~2 of~\cite{AS20} ($b \ge 2$) and $(\log m)^2$ over Corollary~11 of~\cite{KS16} ($b = 1$), and about $(\log m)^{2(1+1/b)}$ over~\cite[Corollary~5]{Koz16}.
  \item On the upper-bound side, Kostochka and R\"odl~\cite[Theorems~3 and~5]{KR10} constructed non-$r$-colourable $b$-simple $m$-uniform hypergraphs of arbitrarily large girth with maximum vertex degree at most $\lceil m r^{m-1} \log r \rceil$ (upper benchmark for Theorem~A) and with at most $c(r,b)(m r^m \log r)^{1+1/b}$ edges (upper benchmark for Theorem~B). A gap of order $(m/\log m)^{1+1/b}$ remains in $m^*_{r,b}(m)$ even for fixed $r, b$, and we make no claim of determining the true order of magnitude.
\end{itemize}

In the complementary regime of \emph{fixed uniformity $m$ and growing palette $r \to \infty$}, Kostochka, Mubayi, R\"odl, and Tetali~\cite{KMRT01} proved $m^*_{r,b}(m) = \Theta_{m,b}((r^{m-1}\log r)^{1+1/b})$; Frieze and Mubayi~\cite{FM13} proved edge-degree threshold $c(m) r^{m-1}\log r$ for simple hypergraphs (beating Theorem~A once $\log r$ exceeds $m$-dependent thresholds of order $m^{2m}\log m$); and recently Dhawan, Methuku, and Vo~\cite{DMV26} and Yu and Zhang~\cite{YZ26} achieved sharp $\log r$-scale list- and DP-colouring bounds for uncrowded hypergraphs of fixed uniformity (the load-sum DP criterion of~\cite[Theorem~1.1]{YZ26} closely parallels \eqref{eq:A}/\eqref{eq:S} in form, though with fixed rank, $r \to \infty$, and existence only). For counting colourings in local-lemma regimes, see also Wanless and Wood~\cite{WW22} and Bernshteyn, Brazelton, Cao, and Kang~\cite{BBCK23}.

\subsection{Asymptotic scope, effective onsets, and conventions}

\begin{remark}[Purely asymptotic nature and positivity tests]\label{rem:onsets}
All constants in our theorems ($300, 400, 500, K^{50}, K^{100}, K^{110}$) are unoptimized and chosen purely to simplify asymptotic verification. Consequently, the explicit hypotheses become non-vacuous only for astronomically large $m$ (or $k$). Table~\ref{tab:onsets} records the first passing integer test points for the logarithm, starting at 3 and treating it as a real parameter sampled at integers (actual proof thresholds $m_0$ are larger still).
\end{remark}

\begin{table}[ht]
\centering
\caption{Integer test points for the explicit asymptotic hypotheses.}
\label{tab:onsets}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Positivity test & First passing integer \\
\midrule
Theorem A ($b=1$) & $\log m>300\log K$ & $2{,}326$ \\
Theorem A ($b\ge 2$) & $\log m>600\log K$ & $5{,}126$ \\
Theorem B (fixed $b$) & $\log m>1600\log K$ & $15{,}431$ \\
Theorem C ($\rho=1,\,2/3,\,1/2$) & $\rho\log m>300\log K$ & $2{,}326;\ 3{,}697;\ 5{,}126$ \\
Theorem G(2) at maximal $b$ & $\log m>4500\log K$ & $48{,}558$ \\
Corollary D ($r=2$, $t=2,3,4$) & $(t-1)\log k>500\log\log k$ & $4{,}168;\ 1{,}886;\ 1{,}179$ \\
\bottomrule
\end{tabular}
\end{table}

In all asymptotic results as $m \to \infty$, the hypotheses are imposed separately at each $m$. In Sections~\ref{sec:schemes}--\ref{sec:boundaries}, the labels Scheme~A, Scheme~B, and Scheme~C are independent of the local scalar parameters $A, B, C$. In the proof body we assume $\mathcal{H}$ has at least one edge unless explicitly stated (the empty-family case $\mu = 0$ gives valid fraction $1 = e^0$ trivially).

\section{A weighted local lemma}\label{sec:wlll}

Consider a finite product of independent random inputs. Let $\{Y_i\}_{i \in \mathcal{I}}$ be finitely many nonnegative bounded random variables, each equipped with a specified finite support $\supp(Y_i)$ of input coordinates such that $Y_i$ is a measurable function of the inputs in $\supp(Y_i)$ alone, and partition $\mathcal{I}$ into groups $G$. Let real numbers $x_i \in [0, 1/2]$ satisfy $x_i \ge 2\E Y_i$ for every $i \in \mathcal{I}$. Suppose that for every $i \in \mathcal{I}$, the sum of $x_j$ over all $j \in \mathcal{I}$ lying in the same group as $i$ or satisfying $\supp(Y_j) \cap \supp(Y_i) \ne \emptyset$ (including $j = i$) is at most $(\log 2)/2$.

For any subset $\mathcal{T} \subseteq \mathcal{I}$ of term indices, write
\[
  W(\mathcal{T}) = \prod_G \left(1 - \sum_{i \in \mathcal{T} \cap G} Y_i\right)_+,
  \qquad Z(\mathcal{T}) = \E W(\mathcal{T}).
\]

\begin{lemma}[Weighted local lemma for nonnegative sums]\label{lem:wlll}
Under the above assumptions, $Z(\mathcal{T}) > 0$ and $Z(\mathcal{T}) \ge (1 - x_i) Z(\mathcal{T} \setminus \{i\})$ for every $\mathcal{T} \subseteq \mathcal{I}$ and every $i \in \mathcal{T}$. Moreover, for the full product $W = W(\mathcal{I})$:
\begin{enumerate}[leftmargin=2em]
  \item $-\log \E W \le 2\sum_{i \in \mathcal{I}} x_i$;
  \item under the tilted probability law with Radon--Nikodym density $W/\E W$, every group sum $\sum_{i \in G} Y_i$ is strictly less than $1$ almost surely;
  \item for any nonnegative measurable test function $f$ depending only on a set $I$ of $h$ inputs, its expectation under the tilted law is at most $\exp(2h\gamma)\,\E f$, where
  \[
    \gamma \;\ge\; \max_u \sum_{j \in \mathcal{I}:\, u \in \supp(Y_j)} x_j
  \]
  (only terms with $\supp(Y_j) \cap I \ne \emptyset$ enter the bound; group-mates disjoint from $I$ are not counted).
\end{enumerate}
\end{lemma}

\begin{proof}
We use the elementary inequality $-\log(1 - x) \le (2\log 2)x \le 2x$ valid for all $x \in [0, 1/2]$. We prove $Z(\mathcal{T}) > 0$ and $Z(\mathcal{T}) \ge (1 - x_i)Z(\mathcal{T} \setminus \{i\})$ by induction on $|\mathcal{T}|$; the base case $\mathcal{T} = \emptyset$ has $Z(\emptyset) = 1$. Given $i \in \mathcal{T}$ in group $G_0$, note that $z \mapsto (1-z)_+$ is $1$-Lipschitz and bounded by $1$ on $[0,\infty)$, so
\[
  W(\mathcal{T} \setminus \{i\}) - W(\mathcal{T})
  \;\le\; Y_i \prod_{G \ne G_0} \left(1 - \sum_{j \in \mathcal{T} \cap G} Y_j\right)_+.
\]
Let $\mathcal{T}' \subseteq \mathcal{T} \setminus \{i\}$ be obtained by deleting all terms in $G_0$ and all terms $j$ with $\supp(Y_j) \cap \supp(Y_i) \ne \emptyset$. Dropping nonnegative terms from the remaining group factors can only increase the product, and the resulting factor $W(\mathcal{T}')$ depends only on inputs disjoint from $\supp(Y_i)$. Because $Y_i$ is a function of $\supp(Y_i)$ and distinct inputs are independent, taking expectations yields
\[
  Z(\mathcal{T} \setminus \{i\}) - Z(\mathcal{T})
  \;\le\; \E\big[Y_i\,W(\mathcal{T}')\big]
  \;=\; (\E Y_i)\,Z(\mathcal{T}').
\]
By the induction hypothesis applied successively to restore the deleted elements $j \in (\mathcal{T} \setminus \{i\}) \setminus \mathcal{T}'$ one by one,
\[
  \frac{Z(\mathcal{T}')}{Z(\mathcal{T} \setminus \{i\})}
  \;\le\; \prod_{j \in (\mathcal{T} \setminus \{i\}) \setminus \mathcal{T}'} (1 - x_j)^{-1}
  \;\le\; \exp\!\left(2 \sum_j x_j\right) \;\le\; \exp(\log 2) \;=\; 2.
\]
Since $2\E Y_i \le x_i$, it follows that $Z(\mathcal{T}) \ge (1 - x_i)Z(\mathcal{T} \setminus \{i\}) > 0$, closing the induction.

Iterating the ratio over all elements of $\mathcal{I}$ gives $\E W \ge \prod_{i \in \mathcal{I}} (1 - x_i) \ge \exp(-2\sum_{i \in \mathcal{I}} x_i)$, proving (1). Part~(2) holds because $W = 0$ whenever any group sum is at least $1$. For~(3), let $\mathcal{I}' = \{j \in \mathcal{I} : \supp(Y_j) \cap I = \emptyset\}$; then $W \le W(\mathcal{I}')$, $f$ is independent of $W(\mathcal{I}')$, and restoring the at most $\sum_{u \in I}\sum_{j:\, u \in \supp(Y_j)} x_j \le h\gamma$ total weight of $\mathcal{I} \setminus \mathcal{I}'$ gives
\[
  \frac{\E[f\,W]}{\E W}
  \;\le\; \frac{\E[f]\,Z(\mathcal{I}')}{Z(\mathcal{I})}
  \;\le\; \E[f] \prod_{j \in \mathcal{I} \setminus \mathcal{I}'} (1 - x_j)^{-1}
  \;\le\; \exp(2h\gamma)\,\E[f]. \qedhere
\]
\end{proof}

Note that indicators $Y_i = \ind_{E_i}$ placed in singleton groups yield ordinary conditioning on simultaneous avoidance $\bigcap_i E_i^c$ when all groups are of this form; when non-indicator cap groups are also present (as in Section~\ref{sec:caps}), the tilted law simultaneously conditions on avoiding all singleton indicators and reweights by the remaining group factors. For background on conditional-law inflation under the local lemma, compare Haeupler, Saha, and Srinivasan~\cite{HSS11}.

\section{The binary completion lemma}\label{sec:binary}

Sections~\ref{sec:binary}--\ref{sec:reverse} present a self-contained proof of the binary completion lemma needed to convert a sparse, high-girth random two-element list system into a sharp-exponent count of valid colourings. Its simultaneous-move and reverse-entropy architecture builds on the sparse-counting framework of L\'opez Sanz~\cite{LS26} together with the irregular Moore bound of Alon, Hoory, and Linial~\cite{AHL02}.

\begin{lemma}[Binary completion lemma]\label{lem:binary}
Fix $c_0 > 0$. Let $m$ be an integer, put $K = \lceil \log m \rceil$, and let $w$ be an integer satisfying $m^{c_0} \le w \le m$. Set
\[
  g = K^{50}, \quad T = K^{20}, \quad u = K^{-49}, \quad S = K^{35}/w, \quad R = 10T + 20, \quad B = \log w - 50\log K.
\]
Consider any finite system of binary clauses $E$ on a finite variable set, where each clause $E$ forbids a single binary word with bits $b_{E,v} \in \{0,1\}$ ($v \in E$), has size $s_E = |E| \in [w/K, 8w]$, and weight $r_E = 2^{1 - s_E}$. Assume that the bipartite incidence graph on clauses and variables has girth strictly greater than $g$, and that every variable $v$ and bit $d \in \{0,1\}$ satisfy
\[
  D_{v,d} = \sum_{E \ni v,\; b_{E,v} = d} r_E \;\le\; B,
  \qquad D_v = D_{v,0} + D_{v,1},
  \qquad M = \sum_E 2^{-s_E}.
\]
Then, uniformly over all such finite systems and all integers $w \in [m^{c_0}, m]$, the fraction of binary assignments satisfying all clauses is at least $\exp(-(1 + o(1))M)$ as $m \to \infty$, with the $o(1)$ error depending only on $m$ and $c_0$.
\end{lemma}

\emph{Notation note.} Throughout Sections~\ref{sec:binary}--\ref{sec:reverse}, $r_E = 2^{1-s_E}$ denotes clause weight and $b_{E,v} \in \{0,1\}$ denotes a forbidden bit; neither the palette parameter $r$ nor the intersection bound $b$ enters Lemma~\ref{lem:binary}.

For the proof of Lemma~\ref{lem:binary}, zero clauses give fraction $1 = e^0$ trivially, so assume at least one clause and discard all isolated variables (which do not affect the satisfying fraction). If $n_0$ non-isolated variables remain, note that every non-isolated variable lies in at least one clause of size at most $8w$, so
\[
  n_0 \;\le\; \sum_E s_E \;\le\; 8w\,2^{8w} M,
  \qquad
  \sum_v D_v \;=\; \sum_E 2 s_E 2^{-s_E} \;\le\; 16w M.
\]
Observe that $Tu = K^{-29}$, $wuS = K^{-14}$, $TwuS = K^6$, $T(wuS)^2 = K^{-8}$, and $R\log w = o(g)$. Note also where the two bounds on $w$ enter: $w \le m$ yields $\log w \le K$ (controlling the exponent in \eqref{eq:rare} and the repair factor $e^{-K^4}$), while $w \ge m^{c_0}$ yields $R = o(w)$ and $m = w^{O(1)}$. Write $\zeta$ for a positive error bounded by $\exp(-\Omega(w/K))$, allowing the implicit constant to vary from line to line. Lemma~\ref{lem:wlll} supplies the local conditioning estimate used in Section~\ref{sec:geometry}.

\subsection{Simultaneous offers}

Fix a finite binary system satisfying the hypotheses of Lemma~\ref{lem:binary}, on its $n_0$ non-isolated variables. Each variable independently receives a fair initial bit in $\{0,1\}$, one offer time with probability $u$ on each of $2T$ rounds and remaining probability $1 - 2Tu$ at infinity, and an independent uniform coin in $[0,1]$. Only offered variables may flip, each at most once. A \emph{satisfier} of a clause $E$ is a variable $v \in E$ whose current bit differs from $b_{E,v}$. For a variable $v$ offered at round $t$ with current (initial) bit $d$, let $B_v$ count clauses for which $v$ is the sole satisfier \textbf{before} round $t$. Deterministic rate constants $a_{v,d,t}$ to be chosen below are fixed for the system.
\begin{itemize}[leftmargin=2em]
  \item In a \emph{soft round} $1 \le t \le T$, flip $v$ independently (given the current state and offers) with probability $a_{v,d,t} x_t^{B_v}$, where $x_t = K^{-10t/T}$.
  \item In a \emph{hard round} $T < t \le 2T$, make a \emph{tentative move} with probability $a_{v,d,t}\ind_{B_v = 0}$. Execute the flip unless some clause satisfied at $v$ has \textbf{all} of its pre-round satisfiers tentative. Veto all such moves simultaneously, with no retesting.
\end{itemize}

Hard rounds preserve every satisfied clause. Decisions read independent inputs only to graph radius $4$ per round, with all constants $a_{v,d,t}$ frozen. A \emph{branch} at $v$ deletes one specified incident clause $E$ from the system while keeping all rate constants $a_{y,d',t}$ unchanged. Every radius needed for local tests below fits within $R$ from the tested variable or clause, and balls of radius $2R + 4$ in the incidence graph are trees by the girth assumption $> g$. Separated branches below a clause therefore depend on disjoint sets of inputs to the required depth.

We record the deletion monotonicity argument. When $v$ receives an offer at round $t$, it has remained stationary at its initial bit from the start. In any incident clause $E$ that $v$ satisfies, $E$ had no effect on other members' moves in previous rounds, because $v$ was a nonmoving satisfier. The other members' current tentative tests in round $t$ also ignore $E$. Their pre-round bits and current tentative flags are therefore identically distributed to (and, on the same coins, equal to) those in the branch with $E$ deleted. In any incident clause $E$ that $v$ fails, $E$ plays no direct role in $v$'s own decision, and cannot indirectly affect $v$'s decision through another incident clause because the local incidence ball is a tree and $v$ was stationary before round $t$. Hence deleting a parent clause $E$ can only release a veto or increase acceptance when the offered variable $v$ satisfies $E$, and changes nothing when $v$ fails $E$. Using the same coin, at every observation time
\[
  \{v \text{ fails } E\} \;\subseteq\; \{v \text{ fails } E \text{ in the branch deleting } E\}.
\]
Indeed there is no later offer at $v$. The same monotonicity applies to a tentative test in place of the full execution decision. Moreover, in a hard round in which a pre-round satisfier of $E$ stays \textbf{non-tentative}, the clause $E$ remains inert for all other members through the end of the round provided this satisfier has never moved or been offered before (being merely vetoed would not suffice).

\subsection{Balancing}

We choose the constants $a_{v,d,t}$ recursively in time $t = 1, \dots, 2T$ so that, conditional only on $v$'s own offer time $t$ and initial bit $d$, the full flip probability of $v$ equals $S$ exactly, while with any single parent clause deleted it lies in $[S, S(1+\zeta)]$. Summing over earlier offer times, each variable then has marginal probability $1/2 + O(\zeta)$ in any deleted branch before and after every round. This proceeds by induction starting from fair initial bits. Specifically, if the deleted-branch flip rates at all earlier times have relative error at most $\Delta = 10 \cdot 2^{-w/K}$, then subtracting the two oriented fluxes shows that the pre-round marginal error is at most $2TuS\Delta$. Products of at most $8w$ such marginals have relative error $O(wTuS\Delta) = O(\zeta)$, and the estimate below restores the same bound $\Delta$ at step $t$.

Write $P_{y,E}$ for the pre-round probability that $y$ fails $E$ in the branch deleting $E$. For an offered pair $(v,d)$, take products over clauses $E \ni v$ with $b_{E,v} \ne d$ (i.e., satisfied by $(v,d)$), and put
\[
  H_{v,d} = \prod_{E \ni v,\; b_{E,v} \ne d} \left[1 - (1 - x)\prod_{y \in E \setminus \{v\}} P_{y,E}\right],
\]
where $x = x_t$ in soft rounds and $x = 0$ in hard rounds. All branch probabilities here are computed for the given system, averaged over earlier histories, with the original rate constants retained when a clause is cut. By tree independence of the separated branches, $H_{v,d}$ is the exact mean acceptance multiplier for a soft flip or hard tentative move, and deleting a parent clause omits only its own factor (if present). Each inner product equals $r_E(1 + O(\zeta))$, so $H_{v,d} \ge \exp(-B - o(1)) \ge K^{50}/(2w)$ and omitting one factor changes the product relatively by $O(2^{-w/K})$. In soft rounds we set $a_{v,d,t} = S / H_{v,d}$.

In a hard round $T < t \le 2T$, allow the vector of rates $a = (a_{v,d,t})$ to vary coordinatewise in the compact box $\prod_{v,d} [0, 2S/H_{v,d}]$. In the branch deleting $E$, the unconditional probability $z_{y,E}$ that $y$ makes a tentative move from the satisfying bit $1 - b_{E,y}$ of $E$ is
\[
  z_{y,E} = \frac{1}{2}\,u\, a_{y,1-b_{E,y},t}\, H^{(-E)}_{y,1-b_{E,y}} \;\le\; 2uS.
\]
The mean acceptance multiplier for an actual hard flip at $(v,d)$ is exactly
\[
  Q_{v,d}(a) = \prod_{E \ni v,\; b_{E,v} \ne d} \left[1 - \prod_{y \in E \setminus \{v\}} \big(P_{y,E} + z_{y,E}\big)\right].
\]
Indeed, the second test vetoes execution precisely when for some clause $E$ satisfied by $(v,d)$, every other member $y \in E \setminus \{v\}$ either fails $E$ before the round or is a tentative satisfier; the execution test reads neighbours' tentative flags rather than their final execution flags. The two events at $y$ are disjoint, and all are evaluated in the branch deleting $E$ because $v$ satisfies $E$. Whenever this execution test passes, the first test ($B_v = 0$) holds automatically. Since $s_E \le 8w$ and $P_{y,E} = 1/2 + O(\zeta)$, the ratio of the enlarged inner product to the original is bounded by $\exp(O(wuS))$, so each inner product increases over its pre-round value by at most $O(r_E w u S)$. Hence $Q_{v,d}(a) \ge H_{v,d}(1 - O(BwuS)) \ge H_{v,d}/2$. The map $a \mapsto S/Q(a)$ is continuous, coordinatewise nondecreasing, and maps the box into itself. Iterating from $a = 0$ converges monotonically in this finite-dimensional box to a fixed point, which we adopt as $(a_{v,d,t})$. Deleting a parent clause again omits only its own factor by the tree argument, and each omitted inner product is at most $2r_E$, closing the induction with branch-flip relative error at most $10 \cdot 2^{-w/K}$ for large $m$.

In particular, $S \le a_{v,d,t} \le 4K^{-15}$ and $|\log(a_{v,0,t}/a_{v,1,t})| = O(D_v)$ by the product formulas. A soft flip or hard tentative move in a specified clause implies the corresponding move in its deleted branch on the same coin, whose unconditional deleted-branch probability (including the offer) is at most $4uS$. For an actual hard flip we may always use this tentative upper bound.

\section{Geometry and rare configurations}\label{sec:geometry}

We give the geometric pruning and rare-configuration estimates in full (following~\cite{LS26} and the irregular Moore bound of Alon, Hoory, and Linial~\cite{AHL02}; for an entropy presentation of the Moore bound see also Babu and Radhakrishnan~\cite{BR14}). In a connected collection of $t \le w^9$ clauses, define its repeat count $U$ as the total number of variable occurrences minus the number of distinct variables. We claim that $U \le 1.01 t$; moreover, discarding $O(t)$ occurrences leaves only \emph{private} variables (appearing in exactly one clause of the collection) whose radius-$R$ balls, each taken with its own clause deleted, are pairwise disjoint.

To prove the claim, let $X$ be any connected subgraph of the incidence graph with polynomially many nodes in $w$, and let $\beta(X) = |E(X)| - |V(X)| + 1$ be its surplus. We show $\beta(X) \le 1 + O(h\log w / g)$, where $h$ counts nodes remaining after repeatedly pruning degree-$1$ leaves. The tree case is immediate. Otherwise pruning leaves preserves $\beta(X)$ and leaves a graph of minimum degree at least $2$. Choose a uniformly random directed edge of the pruned graph and take a non-backtracking walk of length $\lfloor g/3 \rfloor$ (choosing uniformly at each step among the $d_z - 1$ outgoing edges other than the reverse of the incoming edge). By counting incoming choices, the marginal distribution of every directed edge along the walk stays uniform. Because the girth exceeds $g$, the endpoints determine the walk uniquely, so the walk's Shannon entropy is at most $2\log h$. Each step after the first contributes
\[
  \frac{\sum_z d_z \log(d_z - 1)}{\sum_z d_z} \;\ge\; \log(\bar d - 1)
\]
by convexity of $x \mapsto x\log(x-1)$ on $[2,\infty)$, where $\bar d$ is the average degree of the pruned graph. Hence $(\lfloor g/3 \rfloor - 1)\log(\bar d - 1) \le 2\log h$, yielding $\bar d \le 2 + O(\log w / g)$ and thus $\beta(X) \le 1 + O(h\log w / g)$ (the irregular Moore argument~\cite{AHL02}). Applying this to the incidence graph $X$ of the $t$-clause collection gives $U = t - 1 + \beta(X)$ and $h \le t + U$, whence $U \le 1.01 t$ for large $m$.

Now discard the at most $2U$ non-private occurrences. For each private variable whose deleted radius-$R$ ball meets another node of $X$, select a shortest path of length at most $R$ to its first intersection with $X$ and discard that variable. Among the remaining private variables, take a maximal matching of intersecting deleted radius-$R$ balls, join each matched pair by a simple path of length at most $2R$ inside the union of their two balls, and discard both endpoints. All chosen paths have their interiors outside $X$, and both endpoints of every path are variables (because every clause of $X$ already has all its neighbours in $X$). If $l$ paths are selected, the union of $X$ with these $l$ paths has at least $l$ distinct edges leaving $X$ (from distinct starting variables). Each connected component outside $X$ has at least two attachments to $X$ and contributes at least its attachment count minus $1$ to the surplus increase; hence the total surplus increases by at least $l/2$. The pruned node count of the augmented graph is at most $t + U + 2l + 2Rl$, so the surplus estimate gives $l/2 \le O((t + Rl)\log w / g)$. Since $R\log w = o(g)$, this forces $l = O(t)$. All surviving private variables have pairwise disjoint deleted radius-$R$ balls.

At the end of round $2T$, let $J_E$ be the set of satisfiers of clause $E$, put $j_E = |J_E|$, and call a variable \emph{safe} if it is no clause's unique satisfier. Mark a clause $E$ if it is violated ($j_E = 0$) or contains fewer than three safe variables (\emph{shortage}). A connected collection of $t \le w^9$ clauses is \emph{exceptional} if $\sum_E j_E \le 2t$ and at least $t/12$ of its clauses are marked. We claim that its probability is at most
\begin{equation}\label{eq:rare}
  e^{-t K^4} \prod_E 2^{-s_E}.
\end{equation}
Indeed, specify which clauses are marked and for which reason, all satisfying occurrences (at most $2t$ out of at most $8wt$ occurrences), and up to two potentially safe positions on each shortage clause (at most $O(w^2)$ options per clause). The number of such specifications is $\exp(O(t\log w))$. Omit all specified satisfying and safe positions together with the $O(t)$ occurrences discarded by the geometric pruning above. At each remaining occurrence $(v,E)$, the following necessary events depend only on the pairwise disjoint deleted radius-$R$ balls:
\begin{itemize}[leftmargin=2em]
  \item Every non-satisfier must end failing $E$ in the branch deleting $E$, which has probability at most $1/2 + \zeta$.
  \item On a \emph{violated} clause $E$, by hard-round preservation the variable $v$ must already fail $E$ in its deleted branch at the start of the hard phase, an event of probability at most $1/2 + \zeta$. Exclude from this event the subevent that $v$ begins at $b_{E,v}$, receives a hard offer, and flips in its deleted branch. It is contained in the start-of-hard-phase deleted failure, because $v$ has only one offer and so could not have moved earlier; and because $E$ is violated before the round, $v$ would also flip in the full system and permanently satisfy $E$. Subtracting it from the start-of-hard-phase deleted failure reduces the upper bound $1/2 + \zeta$ by at least $TuS/2$.
  \item On a \emph{shortage} clause $E$, additionally exclude the subevent that $v$ begins at $b_{E,v}$, is never offered in any of the $2T$ rounds, and every other clause $F$ satisfied by $(v, b_{E,v})$ has another final satisfier. That subevent forces $v$ to be safe while failing $E$ in the branch deleting $E$. The other satisfiers of each such $F$ can be tested in branches deleting $F$, because $v$ stays stationary throughout and renders $F$ inert. Hence this excluded subevent has probability at least
  \[
    \frac{1 - 2Tu}{2} \prod_{F \ni v,\; b_{F,v} \ne b_{E,v}} \big[1 - (1/2 + \zeta)^{s_F - 1}\big]
    \;\ge\; \frac{K^{50}}{4w}.
  \]
\end{itemize}

At least $tw/(12K) - O(t)$ surviving occurrences lie on marked clauses, and each contributes a factor of at most $(1 - TuS/2)/2$ (since $TuS = K^6/w \ll K^{50}/w$). This saves $\Omega(t w TuS / K) = \Omega(t K^5)$ in the exponent, absorbing all specifications $\exp(O(t\log w))$, the $O(t)$ discarded occurrences, and the $O(tw\zeta)$ marginal errors, which proves \eqref{eq:rare}.

Now exclude all exceptional collections with $w^2 \le t \le 100w^3$ and all stars of $w^2$ distinct clauses sharing the same unique final satisfier. Write $G_2$ for the simultaneous avoidance of all these bad events, and set $W_v = D_v / 2 \le \log w$. Summing $\prod_E 2^{-s_E}$ over all connected $t$-clause collections containing a fixed anchor variable $v$ costs at most $4^t W_v (8w\log w)^{t-1}$: fix a rooted ordered spanning tree of clauses starting at a clause through $v$ (at most $4^t$ tree shapes by depth-first encoding), allow repeats, and select each child clause through a variable of its parent. For a star of $w^2$ clauses centred at $v$, all other members of every clause in the star must fail in their respective deleted branches, and these tests are independent by the local tree structure around $v$; a fixed star costs at most $\prod_E 2r_E$, so summing over stars at $v$ costs at most $(4W_v)^{w^2}/(w^2)!$. Thus the sum of probabilities of all excluded events anchored at $v$ is at most $W_v e^{-3w^2}$ for large $w$, and summing over all anchors $v$ costs at most $M e^{-w^2}$.

The local input at each non-isolated variable consists of its initial bit, its offer time, and its coin. By the degree cap $D_v \le 2\log w$, every variable has degree at most $2^{8w}\log w$. Balls of radius $2R + 4$ and supports of excluded events therefore have size $\exp(O(wR)) = \exp(o(w^2))$. Every input used by an excluded event lies within radius $R$ of some anchor (the centre for a star). Summing the anchor bounds over all variables within radius $R$ of a fixed input gives per-input probability sum at most $e^{-2w^2}$. Applying Lemma~\ref{lem:wlll} with singleton indicators and weights $x_i$ equal to twice these upper bounds gives
\[
  -\log \Prb(G_2) \;\le\; 4 M e^{-w^2}.
\]
Conditioning on $G_2$ multiplies the expectation of any nonnegative local function on a ball of radius $2R + 4$ by at most $1 + e^{-w^2/2}$, and (applying the same bound to complements) changes any local event probability absolutely by at most $e^{-w^2/2}$.

\section{Deterministic repair}\label{sec:repair}

Keep the end-of-process assignment fixed. For each clause $E$, define $M_E$ to be the set of safe variables in $E$ if at least three exist, and $M_E = E$ otherwise. Starting with no active clauses, repeatedly activate any inactive clause all of whose final satisfiers lie in the union of $M_F$ over previously active clauses $F$; assign to each satisfier $v$ of the newly activated clause an earlier active clause $F$ with $v \in M_F$ as its \emph{witness}. Call an active clause a \emph{centre} if it is marked or has at least two satisfiers, and a \emph{leaf} otherwise. A leaf's unique satisfier is by definition unsafe, so its witness $F$ cannot have had $M_F$ consisting solely of safe variables; hence $F$ has a shortage and is a centre. Assign each leaf to the centre that witnesses its unique satisfier.

We claim that on the event $G_2$, every connected component in the intersection graph of active clauses contains fewer than $w^2$ centres at every stage of the activation process. Suppose otherwise, and stop at the first activation creating a component with at least $w^2$ centres. Because the newly added clause has size at most $8w$, it merges at most $8w$ previous components, so the resulting component has $n_c$ centres with $w^2 \le n_c \le 8w^3 + 1$. Select all $n_c$ centres in this component together with all leaves that witness any satisfier of those centres. Next, contract each group consisting of a centre and its assigned leaves inside the full component, take a spanning tree on the $n_c$ contracted groups, and for each of the $n_c - 1$ tree edges include the at most two clauses realizing that link (adding at most $2(n_c - 1)$ leaves). This produces a connected collection of clauses containing witnesses for every satisfier of every included clause, of size $t \le n_c + 8w n_c + 2(n_c - 1) = O(w^4)$. Ordering the selected clauses by activation time, each satisfying occurrence repeats a variable already contained in its earlier witness, so $\sum_E j_E \le U \le 1.01 t$. Subtracting the $t - n_c$ leaf satisfiers leaves total centre satisfiers at most $n_c + 0.01 t$. Hence the number of clauses satisfies $t \le n_c + (n_c + 0.01 t) + 2(n_c - 1)$, yielding $t \le 5 n_c \le 100 w^3$. Since every unmarked centre has at least two satisfiers, at least $(n_c - 0.01 t)/2 \ge t/12$ centres are marked, so this connected collection is exceptional---contradicting $G_2$.

By the star exclusions in $G_2$, each centre has at most $8w \cdot w^2 = 8w^3$ assigned leaves. Thus every final active component contains at most $w^2(1 + 8w^3)$ clauses, and its earliest-activated clause had no satisfiers (was violated). In any subcollection of $s_0$ clauses from a single component, the repeat count is at most $1.01 s_0$ by applying the Section~\ref{sec:geometry} geometry bound to each connected piece. Restricting from $E$ to $M_E$ (each of size at least $3$) can only reduce repeats, so $|\bigcup M_E| \ge 3 s_0 - 1.01 s_0 \ge s_0$. By Hall's marriage theorem, each active component admits a system of distinct representatives $v_E \in M_E$; flip each representative $v_E$ to satisfy $E$ (breaking ties deterministically). Every inactive clause retains at least one satisfier outside the union of active $M_F$, so it remains satisfied. Because every active component contains at least one final violated clause, this deterministic repair produces a satisfying assignment of all $n_0$ non-isolated variables while changing at most $w^2(1 + 8w^3)$ bits per final violation. This completes the existence half of Lemma~\ref{lem:binary}.

\section{Cooling and collision estimates for counting}\label{sec:cooling}

All expectations in this section are taken prior to conditioning on $G_2$. For a clause $E$ of size $s = s_E$, call a \emph{move} a soft flip (in soft rounds) or a hard tentative move (in hard rounds). In any round, consider a specified $j$-subset of $E$ all moving while every variable outside this subset fails $E$ at a specified endpoint (pre-round or post-round) of the round. By deleted-branch monotonicity and tree independence, the probability of this event is at most
\begin{equation}\label{eq:coll}
  (4uS)^j \left(\frac{1}{2} + \zeta\right)^{s-j}.
\end{equation}
Only the specified $j$ variables are required to move. Summing with weight $j$ over all subsets of size $j \ge 2$ yields $O(2^{-s}(suS)^2)$ by the binomial expansion since $suS = o(1)$. In particular, this bounds the expected weight of any multi-flip soft round in which $E$ is violated at either endpoint or a flipping member is its sole satisfier at either endpoint (take the subset of all flipping variables on $E$). In hard rounds it likewise bounds the expected contribution of each vetoing clause weighted by its pre-round number of satisfiers, because all of its at least two satisfiers are tentative.

Let $U_{E,t}$ indicate that clause $E$ is violated just before round $t$, and set $Z_t = \sum_E U_{E,t}$, with $t = 2T + 1$ denoting the terminal state. Put $h_t = 2^s \E U_{E,t} \le 1 + \zeta$ by deletion. In a soft round $1 \le t \le T$, the signed change $U_{E,t+1} - U_{E,t}$ equals the sum over flipping members of the individual changes each flip alone would produce, up to expected absolute error $O(2^{-s}(suS)^2)$: any discrepancy requires at least two flips on $E$ together with a violation at an endpoint or a flipping pre-round sole satisfier, and is bounded by twice the number of flips, so \eqref{eq:coll} applies.

To evaluate the individual loss flux at $v \in E$, freeze $v$ at its forbidden bit $b_{E,v}$ up to round $t$. The probability that all other variables in $E \setminus \{v\}$ fail $E$ just before round $t$, multiplied by $2^{s-1}$, equals $h_t + O(Tu)$: this normalized probability is at most $1 + \zeta$ by deletion on $E \setminus \{v\}$, it appears in $h_t$ with coefficient $1 - (t-1)u$ (from $v$ starting at $b_{E,v}$ with no earlier offer), and the complementary contribution is at most $2(t-1)u(1+\zeta)$ since the other deleted branches are independent of $v$'s offer time. Conditional on $v$ being offered at round $t$ with initial bit $b_{E,v}$, $v$'s exterior flip decision is independent of the frozen test by the tree property and has mean $S(1 + O(\zeta))$. For the individual gain flux, $v$ starts at its satisfying bit $1 - b_{E,v}$, so the other variables evolve up to round $t$ in their deleted branches, all failing with probability $2^{1-s}(1 + O(\zeta))$, while $v$'s flip conditional on that event and its offer has mean $x_t S(1 + O(\zeta))$ from its remaining incident branches. Combining the $s$ members of $E$ gives
\[
  h_{t+1} - h_t \;=\; suS\big(x_t - h_t + O(Tu + suS + \zeta)\big).
\]
Since $h_1 = x_0 = 1$, $|x_t - x_{t-1}| \le 10\log K / T$, and $suS \ge K^{-15}$, iterating the geometric contraction with ratio $1 - suS$ yields $h_{t+1} = x_t + O(K^{-4})$ uniformly over $1 \le t \le T$. Summing over clauses gives
\[
  \E Z_t \;\le\; M\big(x_{t-1} + O(K^{-4})\big), \qquad 1 \le t \le T + 1.
\]

\section{Reverse experiment and entropy}\label{sec:reverse}

Fix the binary system and all offer times. For each variable $v$ offered in a given round, let $p_v$ be its probability of making a soft flip or hard tentative move given the pre-round state. These moves are conditionally independent given the past and offers because each coin is used at most once. In each hard round, also record a binary \emph{flag} for every clause $E$ having at least two pre-round satisfiers, equal to $1$ precisely if all its pre-round satisfiers are tentative, and $0$ otherwise (clauses with fewer than two pre-round satisfiers have flag $0$). Together, the pre-round state, post-round state, and hard flags recover the tentative set uniquely as the union of actual flips and pre-round satisfiers of flagged clauses. Hence the forward transition probability \textbf{including flags} equals the exact product of the individual Bernoulli masses for the recovered tentative vector.

The \emph{reverse experiment} runs rounds $2T, 2T-1, \dots, 1$ backwards on the same offer schedule. Given the post-round state, it draws independent flips on the offered variables using the same soft rule or, in a hard round, just the first test ($a_{v,d,t}\ind_{B'_v = 0}$), replacing probability $0$ on a blocked offer ($B'_v > 0$) by the leakage probability $\xi = w^{-100}$. After generating the predecessor state, with both endpoints known, it draws independent hard flags: for each clause $E$ having $j \ge 2$ pre-round satisfiers it sets the flag to $1$ with probability
\[
  q_E = \prod_{v \text{ a pre-round satisfier of } E} p_v,
\]
where an unoffered variable has $p_v = 0$ and the probabilities $p_v$ are evaluated at the \textbf{forward pre-round state}; all other flags are set to $0$. Every forward trajectory of positive probability has positive reverse probability.

Let $\mathcal{L}$ be the log ratio of forward to reverse transition products, including flags and excluding the equal initial and terminal uniform factors $2^{-n_0}$. We prove $\E[\mathcal{L} \mid G_2] \le (1 + o(1))M$. Any upper bound on a nonnegative local cost computed prior to conditioning multiplies by at most $1 + e^{-w^2/2}$ upon conditioning on $G_2$ by Section~\ref{sec:geometry} (here locality refers to forward inputs with the system and constants fixed).

\medskip\noindent
\textbf{Flags and vetoes.}
The reverse transition first draws an unconstrained predecessor and then samples flags conditionally, so the flag kernel is normalized at every pair of endpoints. Before conditioning on $G_2$, the conditional expectation (given past and offers) of the negative log reverse flag mass is the sum of binary entropies $h_2(q_E)$ over clauses $E$, because each forward flag has exact marginal $q_E$. Whenever $q_E > 0$, we have $p_v \ge S$ for every pre-round satisfier, so $h_2(q_E) \le q_E(1 + j\log(1/S))$. The expected sum of $j q_E$ is bounded via \eqref{eq:coll} applied to the exact set of pre-round satisfiers, which simultaneously bounds the expected number of vetoed variables. In a hard round each vetoed variable contributes $\log(p_v / (1 - p'_v)) \le \log 2$ to the non-flag transition log ratio, where $p'_v$ is its reverse flip probability. Hence flags and vetoes together contribute
\[
  O\big(M T (wuS)^2 \log w\big) \;=\; o(M).
\]
Because each flag surprisal is a nonnegative local quantity, no independence of flags after conditioning on $G_2$ is needed.

\medskip\noindent
\textbf{No tentative move.}
Consider an offered variable $v$ with pre-round bit $d$ making no soft or hard tentative move; its log ratio is $\log((1 - p_v)/(1 - p'_v))$. Let $\widehat p'_v$ denote the reverse probability prior to adding hard leakage $\xi$. Using the derivative bound for $-\log(1 - z)$ on $[0, 1/2]$, this cost is at most
\[
  2\widehat p'_v\,\ind_{\{\widehat p'_v > p_v\}}
  + 2\xi\,\ind_{\{\text{hard round and reverse blocked}\}}.
\]
The first event requires some clause $E$ in which $v$ was the sole pre-round satisfier and gains another satisfier during the round. Keep $v$ fixed and non-tentative throughout this round (it was stationary before); then, given its offer and initial bit, the remaining variables in every clause $v$ satisfies evolve through the round in their deleted branches. Drop the requirement that $v$ be non-tentative after invoking this coupling. For $E$, gaining a satisfier requires all other members of $E$ to fail before the round and at least one of them to move, which costs $O(r_E s_E uS)$ by a union bound over the moving member and the pre-round failures of the rest. Bounding $\widehat p'_v$ by dropping the factor of $E$, the mean multiplier over all other clauses satisfied by $(v,d)$---independent of the gain event on $E$---equals the product defining $H_{v,d}$ evaluated with \textbf{post-round} deleted-branch marginals and with $E$ omitted; this is at most $2 H_{v,d}$ by branch fairness, the cap $D_v \le 2\log w$, and $s_F \le 8w$. Multiplying by $a_{v,d,t}$ yields at most $4S$. Reverse blocking in the same stationary coupling costs $O(D_v)$ by a union bound over post-round sole satisfaction. Multiplying by offer probability $u$ and summing over rounds and variables gives total expected cost
\[
  O\!\left(T u S \sum_E s_E r_E (s_E u S) + T u \xi \sum_v D_v\right) \;=\; o(M).
\]
This coupling uses non-tentative status in hard rounds; vetoed variables were accounted for separately above.

\medskip\noindent
\textbf{Actual flips.}
Extract $\log(a_{v,d,t}/a_{v,1-d,t})$ from every actual flip. Unconditionally, the two opposite log terms cancel in expectation because both oriented flip probabilities equal $uS/2$ exactly. Conditioning on $G_2$ incurs an error of at most $O(T e^{-w^2/2} \sum_v D_v) = o(M)$ by the absolute local probability error and $|\log(a_{v,0,t}/a_{v,1,t})| = O(D_v)$.

For a soft flip in round $t$, the remaining log ratio equals $\beta_t(B'_v - B_v)$, where $\beta_t = 10 t \log K / T$ and $B'_v$ is $v$'s post-round sole-satisfier count. On any clause experiencing at most one flip in round $t$, this sums to $\beta_t(U_{E,t} - U_{E,t+1})$ exactly. On a clause with $j \ge 2$ flips, the discrepancy is bounded by $2j\beta_t$ and vanishes unless a violation occurs at an endpoint or a flipping variable is a sole satisfier there; by \eqref{eq:coll}, the total expected absolute discrepancy is $O(M T (wuS)^2 \log K) = o(M)$. Summing over $1 \le t \le T$, telescoping, and dropping the nonpositive terminal term $-\beta_T Z_{T+1}$ leaves at most
\[
  \sum_{t=1}^T (\beta_t - \beta_{t-1}) Z_t, \qquad \beta_0 = 0.
\]
By the Section~\ref{sec:cooling} cooling bound, its conditional expectation given $G_2$ is at most $(1 + o(1))M$, since with $h = 10\log K / T$ the geometric sum satisfies $\sum_{t=1}^T h e^{-h(t-1)} \le h/(1 - e^{-h}) = 1 + o(1)$ and $K^{-4}\log K = o(1)$.

For an actual hard flip, the remainder vanishes unless $v$ becomes a sole satisfier of some clause $E$ after the round, in which case the cost is at most $\log(1/\xi)$. Such a clause $E$ must have been violated before the round: the newly flipped $v$ was not a pre-round satisfier, and if the nonempty set of pre-round satisfiers had all moved, they would have vetoed one another (including the singleton case by the first test $B = 0$). By hard-round preservation, each such clause can be charged at most once, and by at most one variable. The total hard-flip remainder is therefore at most $\log(1/\xi)\,Z_{T+1}$, whose conditional expectation is $O(M K^{-4}\log w) = o(M)$. Combining all terms establishes $\E[\mathcal{L} \mid G_2] \le (1 + o(1))M$.

\medskip\noindent
\textbf{End of the binary proof.}
Compare the forward trajectory conditioned on $G_2$ with the reverse trajectory started from independent uniform terminal bits; both share the same unconditional offer law, and the equal initial and terminal uniform factors $2^{-n_0}$ cancel. Because $G_2$ is determined by the terminal state $Y$, the log-sum inequality (grouping trajectories by $Y$) together with the log-ratio bound yields
\[
  n_0 \log 2 - H(Y) \;\le\; -\log \Prb(G_2) + \E[\mathcal{L} \mid G_2]
  \;\le\; (1 + o(1))M,
\]
where $H(\cdot)$ denotes Shannon entropy in nats. By \eqref{eq:rare} with $t = 1$ and Section~\ref{sec:geometry} local conditioning, the expected number of bits changed by the Section~\ref{sec:repair} deterministic repair is at most $a = 2 w^2(1 + 8w^3) e^{-K^4} M$. Since $(w/K)M \le \sum_E s_E 2^{-s_E} = \frac{1}{2}\sum_v D_v \le n_0 \log w$, we have $a = o(n_0)$. By subadditivity and concavity of binary entropy, the bit-difference vector has entropy at most $a\log(e n_0 / a) = o(M)$, where $M$ cancels in $n_0/a$ via $n_0 \le 8w 2^{8w} M$ so that $\log(e n_0 / a) = O(w + K^4)$. Because the repaired assignment and the difference vector recover $Y$, the repaired assignment has entropy at least $n_0\log 2 - (1 + o(1))M$.

By Section~\ref{sec:repair}, on the event $G_2$ the deterministic repair outputs a satisfying assignment of the $n_0$ non-isolated variables. Since any random variable supported on a finite set $\mathcal{S}$ has Shannon entropy at most $\log|\mathcal{S}|$, the number of satisfying assignments of the non-isolated variables is at least $\exp(H(\text{repaired})) \ge 2^{n_0}\exp(-(1 + o(1))M)$. This proves Lemma~\ref{lem:binary}. \hfill$\square$

\section{Three restriction schemes}\label{sec:schemes}

We now prove Theorems~A, B, and~C by reducing the $r$-colour matching-word system to Lemma~\ref{lem:binary} via random two-element lists. In each of the three schemes (Schemes~A, B, and~C), we select a deterministic \emph{core} $V_F \subseteq F$ for each edge $F \in \mathcal{H}$ and a deterministic set of \emph{eligible} variables. Independently at each eligible variable, choose a \emph{free slot} with probability $p = w/m$; a free slot receives an ordered pair of uniformly sampled \textbf{distinct} colours from $[r]$. Every non-free (including every ineligible) variable receives a single uniform colour in $[r]$. Inputs at distinct variables are independent, and an independent fair binary choice $d \in \{0,1\}$ within each free pair recovers the original uniform product distribution on $[r]^N$. Put
\[
  A = \log w - 60\log K.
\]

\subsection{Scheme A (Theorem A)}

Set $w = \lfloor m^{\alpha_b}/K^{100} \rfloor$, take $V_F = F$ for every $F \in \mathcal{H}$, and declare a variable $v$ eligible if $r^{b-m} d_v \le A$. Since $\log w \ge \alpha_b \log m - 100\log K - \log 2$, we have $A \ge \alpha_b \log m - 160\log K - \log 2$, so by \eqref{eq:A} the average of $r^{b-m} d_v$ over $v \in F$ is at most $A - 140\log K + O(1) \le A - 20$ for large $m$. By Markov's inequality and $A \le K$, at least $20m/A \ge 10m/K$ positions in every edge $F$ are eligible. Moreover, for every variable $v$ lying in at least one edge, hypothesis \eqref{eq:A} gives the raw degree bound $d_v \le m K r^{m-b}$.

When $b = 1$, perform no further trimming. When $b \ge 2$, set $H_0 = m/K^{10}$. Form the \emph{high pair-degree graph} on variables by joining two distinct variables if their codegree (number of edges containing both) exceeds $r^{m - b - H_0}$; call adjacent vertices in this graph \emph{neighbours}. Summing pair degrees over all edges containing $v$ shows that every variable has at most $m \cdot m K r^{m-b} / r^{m-b-H_0} = m^2 K r^{H_0}$ neighbours. Call a position $v \in F$ \emph{dense} in $F$ if $v$ has at least $b$ neighbours in $F$, and \emph{sparse} in $F$ otherwise. Because $b + 1$ distinct vertices determine at most one edge in a $b$-simple family, choosing $b$ neighbours of a fixed vertex $v$ yields at most $\binom{m^2 K r^{H_0}}{b}$ edges dense at $v$, bounded by
\begin{equation}\label{eq:dense}
  D_{\mathrm{dense}} = (m^2 K r^{H_0})^b.
\end{equation}
On each edge $F$, define its \emph{conflict graph} to consist of all high-pair-degree edges whose two endpoints in $F$ are both sparse in $F$; by definition of sparsity, its maximum degree is at most $b - 1$. Among the free positions of $F$, take a deterministic maximal matching of the induced subgraph of $F$'s conflict graph, and delete both endpoints of every matched edge from this clause only. By maximality, no adjacent sparse pair remains among the retained free positions of $F$. Consequently, any surviving high-pair-degree pair must have at least one dense endpoint in $F$, so at most $2 D_{\mathrm{dense}}$ original edges can retain a specified high-pair-degree pair.

\subsection{Scheme B (Theorem B)}

Here and in Scheme~C take $w = \lfloor m^\rho / K^{100} \rfloor$, with $\rho = 1$ in Scheme~B. In Scheme~B every variable is eligible. We introduce two degree thresholds serving distinct roles. Let
\[
  H = \{v : d_v > (1 - \eta)D\}, \qquad h = |H|, \qquad t_F = |F \cap H|, \qquad Y = \sum_{F \in \mathcal{H}} t_F.
\]
Because every $(b+1)$-tuple of distinct vertices lies in at most one edge, counting ordered $(b+1)$-tuples and applying H\"older's inequality (convexity of $x \mapsto x^{b+1}$) yields
\[
  \sum_F (t_F - b)_+^{b+1} \;\le\; \sum_F (t_F)_{\underline{b+1}} \;\le\; h^{b+1},
  \qquad
  (1 - \eta) D h \;\le\; Y \;\le\; b e_0 + e_0^{b/(b+1)} h,
\]
where the falling factorial $(t)_{\underline{b+1}}$ vanishes for $t \le b$. Since $b/(b+1) \ge 1/2$ and $(1 - 2\eta)^2 = 1 - 4\eta + 4\eta^2 \ge 1 - 4\eta$ for $0 < \eta < 1/4$, we have $(1 - 4\eta)^{b/(b+1)} \le 1 - 2\eta$. Substituting $e_0 \le (1 - 4\eta)D^{1+1/b}$ gives $\eta D h \le b e_0 \le b D^{1+1/b}$, so $h \le b D^{1/b}/\eta$.

Put $\delta = 1/(4b^2)$ and $U = \{v : d_v > D^{1-\delta}\}$. Since $\sum_v d_v = m e_0 \le m D^{1+1/b}$, we obtain $|U| \le m D^{1/b + \delta}$. For each edge $F$, mask all positions in $H \cap F$ whenever $|H \cap F| \le K^2$, and mask all positions in $U \cap F$ whenever $|U \cap F| \le K^2$; define the core $V_F$ to be the unmasked positions of $F$. (Since $(1-\eta)D > D^{1-\delta}$ for large $m$, we have $H \subseteq U$, so in fact at most $K^2$ positions per edge are masked; we use the convenient bound $|V_F| \ge m - 2K^2$.) In Schemes~B and~C there is no matching deletion.

For large $m$ we have $K^2 \ge b$. If $v \in H$, every core $V_F$ containing $v$ must contain at least $K^2$ other members of $H$; double-counting $b$-subsets of $H \setminus \{v\}$ shows that the number of cores containing $v$ is at most $\binom{h-1}{b}/\binom{K^2}{b} \le \binom{h}{b}/\binom{K^2}{b} = o(D)$. Hence every variable belongs to at most $(1 - \eta)D$ cores. Moreover, for any two distinct vertices $v \ne x$, define the \textbf{directed} codegree
\[
  d^*_{vx} = |\{F \in \mathcal{H} : v \in V_F,\; x \in F\}|,
\]
which counts even masked occurrences of $x$. If $v \notin U$, then $d^*_{vx} \le d_v \le D^{1-\delta}$. If $v \in U$, then $v \in V_F$ forces $|U \cap F| > K^2 \ge b + 1$, so each counted edge supplies at least $b - 1$ additional vertices of $U$ distinct from $v$ and $x$; by $b$-simplicity, $d^*_{vx} \le \max(1, |U|)^{b-1} \le m^{b-1} D^{(b-1)(1/b + \delta)}$ (using the empty completion for $b = 1$). Because the exponent gap is $1 - \delta - (b-1)(1/b + \delta) = \frac{3}{4b}$ and $D \ge 2^{m-1}$, the factor $m^{b-1}$ is absorbed and $d^*_{vx} \le D^{1-\delta}$ for all sufficiently large $m$. Including masked occurrences of $x$ in $d^*_{vx}$ is what enables independent tests on stars of the original edges in Section~\ref{sec:caps}.

\subsection{Scheme C (Theorem C)}

Take $V_F = F$ for every $F \in \mathcal{H}$, and declare $v$ eligible if $q d_v \le A$. By \eqref{eq:S}, the same Markov step as in Scheme~A yields at least $10m/K$ eligible positions per edge, and $q \max_v d_v \le m K$ over all non-isolated variables. Denoting maximum pair degree by $D_2$, fixing one edge $F$ containing a pair and charging every other edge $G$ containing that pair in the overlap sum $J$ gives $q D_2 \le q + J$.

\section{Dangerous edges and small exclusions}\label{sec:exclusions}

Under the random list assignment of Section~\ref{sec:schemes}, call a word $w \in \mathcal{C}_F$ \emph{live} if every assigned singleton or pair on $F$ contains its prescribed colour, and call an edge \emph{dangerous} if it has a live word. On a live edge, retain only the unremoved free positions of its core $V_F$, encoding the prescribed colours by their indices $d \in \{0,1\}$ inside the ordered random pairs. Avoiding this induced binary clause guarantees avoiding the live word. We will exclude dangerous cores with more than $8w$ free positions; since $|V_F| \ge m - 2K^2 > 8w$ (and ineligible positions in Scheme~A are singletons), every surviving dangerous core has at least one fixed singleton coordinate, so by the matching property of $\mathcal{C}_F$ its live word is unique.

For the small exclusions below only, test liveness solely on the core $V_F$; call this event \emph{enlarged danger} (its support is $V_F$). Let $a$ count all free positions in $V_F$, and let $s$ count those retained after any Scheme~A matching deletions. Exclude enlarged danger accompanied by $a > 8w$ or $s < w/K$. We claim this costs at most $\mu_F \exp(-\Omega(w/K))$ per edge.

Let $l \ge 10m/K$ be the number of eligible core positions in $V_F$, so $10w/K \le pl \le w$. Conditional on the free locations, matching on $V_F$ costs at most $\mu_F r^{m - |V_F|} 2^a$. Here $r^{m - |V_F|} = 1$ in Schemes~A and~C, while in Scheme~B its logarithm is $O(K^2 \log r) = o(w/K)$ by $\log r \le m/K^{110}$. Taking the binomial average over $a$:
\begin{itemize}[leftmargin=2em]
  \item For $a > 8w$, inserting $4^{a - 8w}$ gives $\E[2^a \ind_{a > 8w}] \le 4^{-8w}(1 + 7p)^l \le 4^{-8w} e^{7pl} \le e^{-(8\log 4 - 7)w}$.
  \item For $a < 2w/K$, inserting $10^{2w/K - a}$ gives $\E[2^a \ind_{a < 2w/K}] \le 10^{2w/K}(1 - 0.8p)^l \le 10^{2w/K} e^{-0.8pl} \le e^{-(8 - 2\log 10)w/K}$.
  \item If $2w/K \le a \le 8w$ and $s < w/K$ (Scheme~A with $b \ge 2$ only), the deleted matching has size at least $j = \lceil a/4 \rceil$ (so $2^a \le 16^j$). Conditional on $a$, the free subset of eligible positions is uniform, so any specified $j$-matching lies inside it with probability at most $(a/l)^{2j}$. Since the conflict graph on the $l$ eligible positions has maximum degree at most $b - 1$ (hence at most $(b-1)l/2$ edges), there are at most $\binom{(b-1)l/2}{j} \le (ebl/j)^j$ matchings of size $j$. Multiplying by $2^a \le 16^j$ yields $(O_b(a/l))^j = \exp(-\Omega(w/K))$ since $a/l = O(Kp)$.
\end{itemize}

\subsection{Geometric exclusions}

In Schemes~A and~B, exclude the following pairs of distinct enlarged dangers:
\begin{itemize}[leftmargin=2em]
  \item In Scheme~A for $b \ge 2$, exclude (i)~any pair sharing two nonadjacent positions (in the high pair-degree graph), (ii)~any pair sharing two adjacent positions if in \emph{each} edge at least one endpoint of that pair is dense (the dense endpoint need not be the same in both edges), and (iii)~any pair both dense at a single common variable.
  \item In Scheme~B, exclude any pair of original edges meeting in at least two positions whose cores intersect ($|F \cap G| \ge 2$ and $V_F \cap V_G \ne \emptyset$).
  \item In Scheme~A for $b = 1$, no pair exclusions are needed.
\end{itemize}

In Scheme~C, exclude any pair of distinct enlarged dangers meeting in at least two positions. Under these exclusions, residual binary clauses meet in at most one variable: in Scheme~A ($b \ge 2$), tests~(i)--(ii) forbid two residual clauses from sharing two retained variables and also prevent two contributing edges at a pivot from sharing a non-neighbour of the pivot, while test~(iii) ensures at most one dense edge contributes at any pivot in Section~\ref{sec:caps}.

In each scheme, exclude cycles of $3 \le t \le g$ distinct enlarged dangers $(F_1, \dots, F_t)$ whose consecutive cores share distinct cyclic junction variables $x_1, \dots, x_t$ (with $x_i \in V_{F_i} \cap V_{F_{i+1}}$, indices modulo $t$):
\begin{itemize}[leftmargin=2em]
  \item In Scheme~A with $b \ge 2$, require for each core $F_i$ of the cycle that if its own two cyclic junctions $x_{i-1}, x_i$ are adjacent in the high pair-degree graph, then at least one of $x_{i-1}, x_i$ is dense in $F_i$. No condition is placed on other cyclic junctions that happen to lie in $F_i$.
  \item In Scheme~C, exclude only \emph{loose} cycles, meaning that nonconsecutive edges are disjoint and consecutive edges meet solely at their junction variable. This suffices because after the pair exclusions rule out incidence $4$-cycles, a shortest incidence cycle among enlarged dangers in Scheme~C has length at least $3$ and no shortcut, hence is loose.
  \item In Schemes~A and~B, all other intersections among the cycle edges are permitted. Every short residual cycle in Scheme~A or~B satisfies these tests; in particular, in Scheme~A ($b \ge 2$), the two junctions $x_{i-1}, x_i$ of a residual clause cannot form an adjacent sparse pair.
\end{itemize}

We now bound the exclusion probabilities. Write $D_0$ for maximum core degree and $D_c$ for an upper bound on the number of closing cores given two distinct junction variables. Take
\[
  D_c =
  \begin{cases}
    r^{m-b-H_0}+2D_{\mathrm{dense}} & \text{in Scheme A for } b\ge 2,\\
    1 & \text{in Scheme A for } b=1,\\
    D^{1-\delta} & \text{in Scheme B}.
  \end{cases}
\]
The number of tested partners of a fixed edge $F$ in Scheme~A or~B is at most $3 m^2 D_c$ (using the shared pair or the common dense variable in~A, and the directed codegree $d^*_{vx}$ at a common core vertex $v$ and a second original vertex $x$ in~B). The number of cyclic tuples of length $t$ rooted at a specified edge $F$ is at most $(m D_0)^{t-2} m^2 D_c$ (up to a harmless factor $2t$ for cyclic orientation/bookkeeping) by choosing the last two junctions before selecting the closing core.

Given any $t$-collection rooted at $F$, the probability that all $t$ edges are enlarged-dangerous is at most
\begin{equation}\label{eq:tcoll}
  \mu_F\, q^{t-1}\, e^{tw}\, r^{2 K^2 t\,\ind_{\mathrm{B}} + b\binom{t}{2}}.
\end{equation}
Indeed, there are at most $|\mathcal{C}_F| r^{t-1}$ colour-word combinations across the $t$ edges. At each variable in the union of the cores, the probability of accommodating the prescribed colours is at most $(1 + p)/r$: a single prescribed colour has probability $\frac{1-p}{r} + \frac{2p}{r} = \frac{1+p}{r}$; two distinct prescribed colours require a free pair matching both, probability $\frac{2p}{r(r-1)} \le \frac{1+p}{r}$; and three or more distinct colours are impossible. For Schemes~A and~B, the union of the $t$ cores has at least $tm - 2 K^2 t\,\ind_{\mathrm{B}} - b\binom{t}{2}$ distinct variables, yielding \eqref{eq:tcoll} (which also covers $t = 2$ for pair exclusions). Since $q D_0 \le m K$, and since $\log_r(q D_c) \le -H_0/2$ in Scheme~A ($b \ge 2$) and $-\Omega_b(m)$ in Scheme~A ($b = 1$) and Scheme~B, the saving $-\log_r(q D_c)$ absorbs both the base-$r$ costs $b g^2/2 + 2 K^2 g\,\ind_{\mathrm{B}}$ and the natural-log costs $gw + g\log(m^2 K)$ (converted via $\log r \ge \log 2$) uniformly even as $r$ grows. Hence all exclusions rooted at $F$ have total probability at most $\mu_F \zeta$.

In Scheme~C, the pair-exclusion sum rooted at $F$ is at most $\mu_F r e^{2w} J$. A loose $t$-cycle uses $t(m-1)$ distinct variables, giving probability at most $\mu_F q^{t-1} e^{tw} r^t$, with at most $(m D_0)^{t-2} m^2 D_2$ rooted choices and $q D_2 \le q + J \le 2\exp(-\min(c, \frac{\log 2}{2}) m^\rho)$. Every remaining factor beyond $\mu_F$ and this saving costs $\exp(O(g(w + \log r + \log m))) = \exp(o(m^\rho))$, again giving total rooted probability at most $\mu_F \zeta$. For the additional events in Theorem~C, exclude the event that some choice of bits in the free pairs realizes the bad event together with the sampled auxiliary inputs. Conditional on the free locations on its support of size at most $m$, summing over at most $2^a$ bit choices (each having the correct uniform marginal) and averaging over $a \sim \mathrm{Bin}(\le m, p)$ multiplies the original probability by at most $(1 + p)^m \le e^w$. Each such exclusion uses between $1$ and $m$ inputs.

Place every small exclusion in its own singleton group for Lemma~\ref{lem:wlll}. The total probability through any input is at most $D_0 q \zeta + e^{-w} = \zeta$. In the counting version, the global sum of exclusion probabilities is at most $\mu \zeta + \mu e^{-w} = o(\mu)$; the existence version needs no global sum bound.

\section{Controlling sign loads without a bound on the alphabet}\label{sec:caps}

We enforce the binary degree caps $D_{v,d} \le B$ without assuming an upper bound on $r$ in Scheme~A: for very large palettes, one cannot assign a single alphabet-independent probability to an event reading the entire star of a vertex.

For each original edge $F \in \mathcal{H}$, define its \emph{residual mass} to be $2^{-s}$ if a word of $\mathcal{C}_F$ is live and both length tests ($a \le 8w$ and $s \ge w/K$) pass, and $0$ otherwise; this depends only on the original inputs of $F$. Conditional on the free set, its expectation is at most $\mu_F 2^{a_{\mathrm{all}} - s}$, where $a_{\mathrm{all}}$ counts all free positions of $F$. In Scheme~B, the masked positions give mean inflation $(1 + p)^{m - |V_F|} \le (1 + p)^{2K^2} = 1 + O(K^{-98})$. In Scheme~C and Scheme~A ($b = 1$) there is no inflation. In Scheme~A ($b \ge 2$), a deleted matching of size $j$ inflates the weight by $4^j$. Expanding $4^j = (1+3)^j$ over submatchings and upper-bounding by summing over all matchings of free vertices in the conflict graph (which has at most $(b-1)m/2 \le bm$ edges) gives
\begin{equation}\label{eq:infl}
  \E[4^j] \;\le\; \sum_{i \ge 0} \frac{(3 b m p^2)^i}{i!}
  \;\le\; \exp(3 b m p^2) \;=\; 1 + O_b(K^{-200}).
\end{equation}
Defining $M$ as the sum of residual masses over all $F \in \mathcal{H}$ (even on unaccepted restrictions), we obtain $\E M \le (1 + o(1))\mu$ before tilting.

Fix an eligible variable $v$ and index $d \in \{0,1\}$. Count only edges $F$ with $v \in V_F$, omitting edges dense at $v$ in Scheme~A with $b \ge 2$. Let $Z_F = 2^{1-s}$ if both length tests pass, $v$ is free and retained, and a live word of $\mathcal{C}_F$ uses index $d$ at $v$; otherwise set $Z_F = 0$. Note that $Z_F$ is measurable with respect to the inputs on $F$ alone (because the sparse/dense labels, conflict graph, and deterministic maximal matching depend only on $F$), and $Z_F \le B_* := 2^{1 - w/K}$. After the small exclusions (specifically test~(iii) in Scheme~A), at most one dense edge can contribute at $v$. Under the original independent product law,
\begin{equation}\label{eq:ZFmean}
  \E Z_F \;\le\; (1 + O_b(K^{-98}))\,p\,\mu_F,
\end{equation}
where the relative error is $O_b(K^{-200})$ in Scheme~A and $O(K^{-98})$ from $(1+p)^{2K^2}$ in Scheme~B. Indeed, the pivot $v$ must be free and its index $d$ must receive a prescribed colour, probability $p/r$ per word in $\mathcal{C}_F$; conditional on this, matching on $F \setminus \{v\}$ and multiplying by $2^{1-s}$ costs at most $q$ times the inflation factor above (discarding conflict edges touching $v$ in \eqref{eq:infl}, since a retained pivot cannot be matched).

Let $N_v$ denote the set of high-pair-degree neighbours of $v$ in Scheme~A for $b \ge 2$, and $N_v = \emptyset$ otherwise. Conditional on the input at $v$ and \textbf{all} inputs at $N_v$,
\begin{equation}\label{eq:ZFcond}
  \E[Z_F \mid v, N_v] \;\le\; a_F \;:=\;
  \begin{cases}
    (1 + O_b(K^{-98}))\, q r^{b-1} & \text{in Scheme A for } b \ge 2,\\
    (1 + O_b(K^{-98}))\, q & \text{otherwise},
  \end{cases}
\end{equation}
with uniform error constants. To prove \eqref{eq:ZFcond}, note that fixing the input at $v$ leaves at most one candidate word in $\mathcal{C}_F$. Drop its colour-matching tests at the $j' \le b - 1$ neighbours of $v$ in $F$ (remembering $F$ is not dense at $v$) and drop those neighbours from the retained length $s$, losing at most a factor $r^{j'} \le r^{b-1}$ relative to $q$ before accounting for deletions among the remaining unconditioned positions. Each dropped sparse neighbour has at most $b - 2$ conflict neighbours in $F \setminus \{v\}$, so at most $(b-1)(b-2) \le b^2$ unconditioned positions can be forcibly deleted by matching with a dropped neighbour. Let $L$ count how many of these at most $b^2$ candidate positions are free, and let $J'$ count matched pairs entirely within the unconditioned positions; then $a_{\mathrm{rem}} - s_{\mathrm{rem}} \le 2J' + L$, so the inflation is at most $2^L 4^{J'}$. Since $\E[4^L] \le (1 + 3p)^{b^2}$ and $\E[16^{J'}] \le \exp(15 b m p^2)$ by the expansion \eqref{eq:infl} with $15$ in place of $3$, Cauchy--Schwarz yields
\[
  \E[2^L 4^{J'}] \;\le\; (1 + 3p)^{b^2/2} \exp(15 b m p^2 / 2) \;=\; 1 + O_b(K^{-98}),
\]
proving \eqref{eq:ZFcond}. Across all three schemes, the deterministic core/eligibility degree caps imply $\sum_F a_F \le A + 1$ for large $m$.

Now set $l = m^4$, $C = B - 2$, and $C' = C - l B_* = B - 2 - o(1) > 0$. Create one Lemma~\ref{lem:wlll} group for each eligible pair $(v,d)$. For every ordered $l$-tuple $(F_1, \dots, F_l)$ of distinct counted edges, include the nonnegative term
\[
  Y_{F_1,\dots,F_l} \;=\; (C')^{-l} \prod_{i=1}^l Z_{F_i}
\]
if and only if the sets $F_i \setminus (\{v\} \cup N_v)$ are pairwise disjoint; declare its support to be $\bigcup_{i=1}^l F_i$. On avoidance of the small exclusions, any two distinct counted edges with $Z_{F_i} > 0$ automatically satisfy this disjointness: in Scheme~A ($b \ge 2$), a common vertex outside $\{v\} \cup N_v$ yields a shared nonadjacent pair with $v$, excluded by test~(i); in Scheme~A ($b = 1$), edges are linear; in Scheme~B, the cores meet at $v$, so a second shared original vertex is excluded; and in Scheme~C, any two edges sharing two positions are excluded. Whenever $\sum_F Z_F > C$, greedy selection shows that after choosing fewer than $l$ positive terms the remaining sum still exceeds $C - (l-1)B_* > C'$, so the group sum exceeds $1$. Conversely, keeping the group sum strictly below $1$ forces $\sum_F Z_F \le C$, hence $D_{v,d} \le C + B_* < B$ even after adding the at most one dense contributor at $v$.

Conditional on the inputs on $\{v\} \cup N_v$, the factors $Z_{F_1}, \dots, Z_{F_l}$ in any included tuple are mutually independent because the sets $F_i \setminus (\{v\} \cup N_v)$ are disjoint and each $Z_{F_i}$ depends only on $F_i$. Put $\theta = (A+1)/C'$. Since $A, C' \le K$, $B - A = 10\log K$, and $l B_* = o(1)$, we have $1 - \theta \ge 9\log K / K$, so the entire group has expected sum at most $\theta^l \le \exp(-9 m^4 \log K / K) \le e^{-2 m^3}$ for large $m$. For all tuples containing a fixed original edge $F$ in one of the $l$ positions, retain the true conditional expectation $\E[Z_F \mid v, N_v]$ in that slot, apply \eqref{eq:ZFcond} in the remaining $l - 1$ slots, sum over all other counted edges, and only then take the outer expectation over $(v, N_v)$. Using \eqref{eq:ZFmean}, the total expected weight of all tuples in group $(v,d)$ containing $F$ is at most
\[
  l (C')^{-1} \theta^{l-1} \E Z_F \;\le\; e^{-m^3} \mu_F.
\]
The cancellation of the palette size $r$ in \eqref{eq:ZFmean} is crucial here. Summing over all $2m$ pairs $(v,d)$ with $v \in F$ costs at most $2m e^{-m^3} \mu_F$ per edge $F$. Hence the global expected cap weight is at most $2m e^{-m^3} \mu$, and the Lemma~\ref{lem:wlll} weight $x = 2\E Y$ summed over all cap terms touching an input at variable $u$ is at most $4m e^{-m^3} q d_u$. In Schemes~A and~C, $q d_u \le m K$ uniformly (even for arbitrarily large $r$ in Scheme~A). In Scheme~B, $\log r \le m/K^{110}$ gives $q d_u \le q e_0 \le \exp(m^2/K^{110})$ (this bound affects only the cap terms; the small exclusions in Scheme~B use exclusively cores).

Crucially, the declared support of each product $Y_{F_1,\dots,F_l}$ is $\bigcup_{i=1}^l F_i$, even though we conditioned on $N_v$ to upper-bound its expectation: both $N_v$ and tuple membership are deterministic, so the size of $N_v$ never enters Lemma~\ref{lem:wlll}. Cap terms have support size at most $l m = m^5$, geometric exclusions at most $g m$, and additional events at most $m$. The per-input weight bound in Lemma~\ref{lem:wlll} satisfies $\gamma = \exp(-\Omega(w/K))$, and every group has exponentially small total weight, so $m^5 \gamma = o(1)$ verifies all hypotheses of Lemma~\ref{lem:wlll}.

On the resulting tilted probability law, all small exclusions are avoided and all binary degree caps $D_{v,d} \le B$ hold. In the residual incidence graph, $4$-cycles are forbidden by the pair exclusions, and any shortest cycle of length at most $g$ with at least three clauses would have triggered a cycle exclusion. (In Scheme~C, the parent enlarged dangers of such a residual cycle contain an incidence cycle of at most that many sets; by the pair exclusions a shortest such cycle has at least three sets and no shortcut, so it is loose by Section~\ref{sec:exclusions} and was excluded.) Thus all hypotheses of Lemma~\ref{lem:binary} hold almost surely under the tilted law, and all additional events in Theorem~C are avoided. Moreover, in the counting version, $\sum x_i \le 2\mu(\zeta + 2m e^{-m^3} + e^{-w}) = o(\mu)$, so $\E W \ge e^{-o(\mu)}$, and applying Lemma~\ref{lem:wlll}(3) to each original edge $F$ separately gives $\E_{\mathrm{tilted}}[M] \le (1 + o(1))\mu$.

Under the initial product law followed by independent fair choices in all free pairs, the colours are independent and uniform on $[r]^N$. Write $\Phi$ for the conditional valid fraction among those fair choices given the random list restriction. Because $0 \le W \le 1$, Lemma~\ref{lem:binary} and Jensen's inequality yield
\[
  \Prb(\mathrm{valid}) \;\ge\; \E[W \Phi]
  \;=\; (\E W)\,\E_{\mathrm{tilted}}[\Phi]
  \;\ge\; e^{-o(\mu)} \E_{\mathrm{tilted}}\!\big[\exp(-(1 + o(1))M)\big]
  \;\ge\; \exp(-(1 + o(1))\mu).
\]
When auxiliary inputs are present in Theorem~C, the fraction of colour assignments admitting some valid auxiliary completion is at least the joint probability above. With only the local incident-mass condition on additional events, positivity of $\E W$ and Lemma~\ref{lem:binary} give existence. In Theorem~C with no hypergraph edges ($\mathcal{H} = \emptyset$), Lemma~\ref{lem:wlll} applies directly to the additional events without introducing free pairs. This proves Theorems~A, B, and~C. \hfill$\square$

\section{Boundaries of the edge estimates and uniform extension to growing $b$}\label{sec:boundaries}

\subsection{An existence-only total-size bound uniform in all $r$}

Fix $b \ge 1$ and impose \textbf{no} upper bound on $r \ge 2$. Given an unsatisfiable $b$-simple $m$-uniform matching-word system $\mathcal{H}$ with $m > 2b$, remove from each edge $b$ vertices of maximum original degree (breaking ties arbitrarily). The trimmed $(m-b)$-sets remain distinct because any two original edges share at most $b$ vertices. Restricting each matching word list to the trimmed edge preserves the matching property, and any valid assignment for the trimmed system satisfies the original system. Thus the trimmed $(m-b)$-uniform $b$-simple system is unsatisfiable.

Applying both Theorem~A (at uniformity $m' = m - b$) and the symmetric Lov\'asz Local Lemma (which allows maximum trimmed vertex degree up to $r^{m'-1}/(e m')$ since $e r^{1-m'} m' d_{\mathrm{trim}} \le 1$) shows that for all sufficiently large $m$ (depending only on $b$), uniformly in $r \ge 2$, the trimmed hypergraph must contain a vertex $v_0$ of trimmed degree at least
\[
  d \;=\; \max\!\left(
    \left\lfloor \frac{\alpha_b}{2} r^{m - 2b} \log(m - b) \right\rfloor,\;
    \left\lfloor \frac{r^{m - b - 1}}{e(m - b)} \right\rfloor
  \right).
\]
Each trimmed edge containing $v_0$ lost a distinct $b$-set of vertices (as $v_0$ together with that $b$-set determines the original edge by $b$-simplicity), and every removed vertex has original degree at least $d$. Writing $H' = \{v : d_v \ge d\}$ and $h = |H'|$, we have $\binom{h}{b} \ge d$ and hence $h \ge d^{1/b}$. By the convexity inequality of Section~\ref{sec:schemes}, $d h \le b e_0 + e_0^{b/(b+1)} h$. If $e_0 < c_b d^{1+1/b}$ with $c_b = 1/(4b)$, then $b e_0 < \frac{1}{4} d h$ and $e_0^{b/(b+1)} h < (1/4)^{1/2} d h = \frac{1}{2} d h$, a contradiction. Therefore every unsatisfiable system satisfies the existence-only bound
\[
  e_0 \;\ge\; \frac{1}{4b}\, d^{1 + 1/b}.
\]
This adapts the classical high-degree trimming method of Erd\H{o}s--Lov\'asz~\cite{EL75} and Kozik~\cite{Koz16}. Note that for $b = 1$, Theorem~A strictly dominates the symmetric local lemma in $d$ for every $r \ge 2$ (gaining a factor of order $m\log m$), whereas for $b \ge 2$ and large $r$ (specifically $r^{b-1} > \frac{e}{4}(m-b)\log(m-b)$, which includes all $r$ outside the palette range of Theorem~B), the elementary local-lemma term $\lfloor r^{m-b-1}/(e(m-b))\rfloor$ is the larger input.

\subsection{A barrier for near-full cores}

Fix $b \ge 1$, $r \ge 2$, and $\varepsilon > 0$. By the prime number theorem, choose a prime $P \sim (1 + \varepsilon) D^{1/b}$; for large $m$, $P \ge m$. Consider the classical finite-field polynomial-graph hypergraph (compare~\cite{EL75,KR10}) consisting of the graphs of all polynomials of degree at most $b$ over $\F_P$ evaluated at $m$ fixed distinct arguments in $\F_P$. Distinct graphs agree in at most $b$ coordinates, so the family is $b$-simple, with $P^{b+1} = (1 + \varepsilon + o(1))^{b+1} D^{1+1/b}$ edges and $m P$ vertices. Even after deleting $o(m)$ positions uniformly from every edge, the average core degree remains at least $(1 - o(1))P^b > (1 + o(1))D$. This rules out improving the leading constant $1$ in Theorem~B merely by constructing almost-full cores of maximum degree $(1 + o(1))D$, while placing no upper bound on $m^*_{r,b}(m)$ itself.

\subsection{Uniform extension to growing intersection bounds}

The fixed-$b$ proof extends uniformly to growing $b$, and the degree bound extends without any upper cap on $b$:

\begin{thmG}
There exist an absolute constant $m_0$ and a function $\varepsilon(m) \to 0$ depending only on $m$ such that for every $m \ge m_0$, every $N$, every $b$-simple $m$-uniform family $\mathcal{H}$, and all matching lists $\{\mathcal{C}_F\}$, the valid fraction is at least $\exp(-(1 + \varepsilon(m))\mu)$ under either of the following conditions:
\begin{enumerate}[leftmargin=2em]
  \item \emph{(Degree, unrestricted $b \ge 1$ and $r \ge 2$.)} For every integer $b \ge 1$ and every integer $r \ge 2$,
  \[
    \max_{F \in \mathcal{H}} \frac{1}{m}\sum_{v \in F} d_v
    \;\le\; r^{m-b}\big(\alpha_b \log m - 301\log K\big).
  \]
  \item \emph{(Total size, growing $b$.)} For every integer $b$ with $1 \le b \le m^{1/3}/K^{50}$ and every integer $r \ge 2$ with $\log r \le m/(b^3 K^{110})$,
  \[
    |\mathcal{H}| \;\le\; (1 - 4\eta) D^{1 + 1/b},
    \qquad D = r^{m-1}\log(m/b^2),
    \qquad \eta = \frac{400\log K}{\log(m/b^2)}.
  \]
\end{enumerate}
\end{thmG}

\begin{remark}[Regime of novelty for Theorem G]\label{rem:noveltyG}
As in Remark~\ref{rem:noveltyA}, part~(1) enters the asymmetric local-lemma regime as soon as $r^{b-1}/(m\log m) \to \infty$; since $r^{b-1} \ge 2^{b-1}$, this happens for \emph{every} $r \ge 2$ once $b - 1 - \log_2(m\log m) \to \infty$. Furthermore, for $b \gg \log m$ the implied edge-degree bound $(\alpha_b - \varepsilon)\frac{m}{b}r^{m-b}\log m$ is smaller than Akhmejanova and Shabanov's fixed-$b$ threshold $(2e)^{-4} m r^{m-b}$ (which requires $m > m_0(b)$). The non-LLL content of part~(1) is therefore $b \lesssim \log_2 m$ (with uniformity in $b$ and the sharp count \eqref{eq:C}), whereas \textbf{part~(2)---the uniform growing-$b$ edge-count theorem up to $b \le m^{1/3}/K^{50}$---is unaffected by the local lemma and represents the substantive growing-$b$ advance}.
\end{remark}

\begin{proof}[Proof of Theorem G]
We first verify the uniform growing-$b$ estimates throughout $1 \le b \le m^{1/3}/K^{50}$ (so $m/b^3 \ge K^{150}$) for part~(2) and for the Scheme~A hypothesis with $\alpha_b \log(m/b) - 300\log K$, and then deduce part~(1) for all $b \ge 1$.

In Scheme~A, take $w = \lfloor (m/b)^{\alpha_b}/K^{100} \rfloor$ and, for $b \ge 2$, $H_0 = m/(b K^{10})$. In Scheme~B, take $w = \lfloor m/(b^2 K^{100}) \rfloor$. In both schemes $w \ge m^{1/4}$ for large absolute $m_0$, so Lemma~\ref{lem:binary} applies with a single uniform error $\varepsilon_1(m) \to 0$. In Scheme~A, the average of $r^{b-m} d_v$ on every edge remains at least $20$ below $A = \log w - 60\log K$, preserving at least $10m/K$ eligible positions per edge. For Scheme~A with $b \ge 2$, the base-$r$ logarithm of $D_{\mathrm{dense}}$ in \eqref{eq:dense} is at most $O(b K) + m/K^{10} = o(m)$. Moreover, in Scheme~A for $b \ge 2$ (no matching deletion occurs when $b = 1$ or in Scheme~B), using $p = w/m \le (bm)^{-1/2}K^{-100}$ we have
\[
  b K p = o(1), \qquad b m p^2 \le K^{-200}, \qquad b^2 p \le \sqrt{b^3 / m}\, K^{-100} \le K^{-175}.
\]
Hence the small-length union bound in Section~\ref{sec:exclusions} is $(O(b a / l))^j = \exp(-\Omega(w/K))$, and \eqref{eq:infl}--\eqref{eq:ZFcond} hold with absolute constants in their relative error terms (the factor $r^{b-1}$ from ignoring at most $b - 1$ neighbours is already present in \eqref{eq:ZFcond}).

In Scheme~B, replace $K^2$ by $b K^2$ in both mask cutoffs. Convexity still yields $h \le b D^{1/b}/\eta$, and the high-vertex core bound becomes
\[
  \frac{\binom{h-1}{b}}{\binom{b K^2}{b}}
  \;\le\; \frac{\binom{h}{b}}{\binom{b K^2}{b}}
  \;\le\; D \left(\frac{1}{\eta(K^2 - 1)}\right)^b \;=\; o(D)
\]
uniformly in $b$. With $\delta = 1/(4b^2)$, the directed codegree bound $d^*_{vx} \le D^{1-\delta}$ holds uniformly because $1 - \delta - (b-1)(1/b + \delta) = \frac{3}{4b}$ and $b\log m = o((\log D)/b)$. At most $2b K^2$ positions per edge are masked (in fact at most $b K^2$), yielding log loss $O(b K^2 \log r) = o(w/K)$ for enlarged danger (by $\log r \le m/(b^3 K^{110})$) and residual mass inflation at most $\exp(2b K^2 p) = 1 + O(K^{-98})$. The core degree cap $(1-\eta)Dq$ lies at least $20$ below $A$.

In \eqref{eq:tcoll}, the Scheme~B mask penalty becomes $2b K^2 t$. Converting natural-log costs via $\log r \ge \log 2$, all positive log costs beyond $\mu_F$ and $q D_c$ are at most
\[
  O\big(g w + b g^2 + b g K^2 \ind_{\mathrm{B}} + g\log m\big).
\]
In Scheme~B, since $g = K^{50}$ and $b^3 K^{100}/m \le K^{-50}$, every term is $o(m/b^2)$, whereas $\log_r(q D_c) = -(m-1)/(4b^2) + (1-1/(4b^2))\log_r \log(m/b^2) = -\Omega(m/b^2)$. In Scheme~A with $b \ge 2$, the explicit ratios against $H_0 = m/(b K^{10})$ are
\[
  \frac{g w}{H_0} \le \left(\frac{b}{m}\right)^{1/2} K^{-40},
  \qquad \frac{b g^2}{H_0} = \frac{b^2 K^{110}}{m} \le m^{-1/3} K^{10},
  \qquad \frac{g \log m}{H_0} \le \frac{b K^{61}}{m},
\]
all $o(1)$ uniformly, while $\log_r(q D_c) \le -H_0/2$. The linear case $b = 1$ of Scheme~A is unchanged. In both schemes the polynomial support bounds, $q D_0 \le m K$, the raw degree bounds after \eqref{eq:ZFcond}, and the gap $B - A = 10\log K$ remain valid with absolute constants. This proves part~(2) and establishes part~(1) with $\alpha_b \log(m/b) - 300\log K$ for $1 \le b \le m^{1/3}/K^{50}$.

To remove the upper cap on $b$ in part~(1), split into three cases for $m \ge m_0$:
\begin{itemize}[leftmargin=2em]
  \item \emph{$b = 1$:} Since $\log m - 301\log K \le \log m - 300\log K$, Theorem~A for $b = 1$ applies directly.
  \item \emph{$2 \le b \le 2\log_2 m + 2$:} For large absolute $m_0$, we have $b \le m^{1/3}/K^{50}$ and $b \le 3 K$, so $\frac{1}{2}\log b \le \frac{1}{2}\log(3K) \le \log K$. Therefore
  \[
    \alpha_b \log m - 301\log K \;=\; \frac{1}{2}\log(m/b) + \frac{1}{2}\log b - 301\log K
    \;\le\; \frac{1}{2}\log(m/b) - 300\log K,
  \]
  and the uniform Scheme~A bound proved above applies.
  \item \emph{$b > 2\log_2 m + 2$:} Then $r^{b-1} \ge 2^{b-1} > 2m^2$. For every edge $F \in \mathcal{H}$,
  \[
    \sum_{G \in \mathcal{H}:\, G \cap F \ne \emptyset} \mu_G
    \;\le\; q \sum_{v \in F} d_v
    \;\le\; \frac{1}{2} m r^{1-b} \log m
    \;<\; \frac{\log m}{4m} \;=:\; \kappa.
  \]
  Set $x_G = (1 + 2\kappa)\mu_G \in [0, 1/2)$ for each $G \in \mathcal{H}$. Because $\kappa < 0.1$ for all $m \ge 2$, Bernoulli's inequality yields
  \[
    x_F \prod_{G \cap F \ne \emptyset,\; G \ne F} (1 - x_G)
    \;\ge\; (1 + 2\kappa)\mu_F \big(1 - (1 + 2\kappa)\kappa\big)
    \;=\; (1 + \kappa - 4\kappa^2 - 4\kappa^3)\mu_F \;\ge\; \mu_F.
  \]
  By the asymmetric Lov\'asz Local Lemma, the valid fraction is at least $\prod_F (1 - x_F) \ge \exp(-(1 + 3\kappa)\mu) = \exp(-(1 + O(\frac{\log m}{m}))\mu)$ (if $\mathcal{H}$ is empty then $\mu = 0$ and the fraction is $1$).
\end{itemize}
Taking $\varepsilon(m)$ to be the maximum of the three case errors completes the proof of Theorem~G.
\end{proof}

(The growing-$b$ statement does not assert uniform optimality for the Section~\ref{sec:boundaries} polynomial-graph example.)

\section{A diagonal hypergraph Ramsey application}\label{sec:ramsey}

\begin{corD}
Fix integers $t, r \ge 2$. For all sufficiently large $k$, put
\[
  m = \binom{k}{t},
  \qquad \Lambda = (t - 1)\log k - 500\log\log k,
  \qquad n = \left\lfloor \big((k - t)!\, r^{m - 1} \Lambda\big)^{1/(k - t)} \right\rfloor .
\]
Place one $r$-colour variable on each $t$-subset of $[n]$, and attach to every $k$-subset $F \subseteq [n]$ an arbitrary matching $\mathcal{C}_F$ of forbidden $r$-colour words on $\binom{F}{t}$. Then the fraction of $r$-colourings of $\binom{[n]}{t}$ avoiding all forbidden words is at least $\exp(-(1 + o(1))\mu)$ as $k \to \infty$; since every matching has $|\mathcal{C}_F| \le r$, one has $\mu \le r^{1-m}\binom{n}{k}$ (with equality for constant words), so the valid fraction is at least
\[
  \exp\!\left(-(1 + o(1)) r^{1-m} \binom{n}{k}\right).
\]
In particular, taking all constant words on every $k$-subset yields the diagonal hypergraph Ramsey lower bound $R_r^{(t)}(k) > n$.
\end{corD}

\begin{proof}
We have $\log_r n = (1 + o(1)) k^{t-1} / t!$. Set $\rho = (t - 1)/t$. Directly from the floor definition of $n$, the common scaled vertex degree $\lambda = r^{1-m}\binom{n-t}{k-t}$ satisfies
\[
  \lambda \;\le\; \frac{n^{k-t}}{(k-t)!\, r^{m-1}} \;\le\; \Lambda
  \;\le\; \rho \log m - 300\log K
\]
for sufficiently large $k$ (and in fact $\lambda = \Lambda(1 - O(k^2/n))$), verifying the load condition in \eqref{eq:S}. For a fixed $k$-subset, an overlap of at least two $t$-edges requires at least $t + 1$ vertices of $[n]$ in common, so the weighted-intersection sum in \eqref{eq:S} is
\[
  J \;=\; \sum_{j = t+1}^{k-1} \binom{k}{j}\binom{n - k}{k - j} r^{\binom{j}{t} - m}.
\]
For $t + 1 \le j \le k/2$, using $\binom{k}{j} \le k^j$ and comparing $\binom{n-k}{k-j}$ to $\binom{n-t}{k-t}$ by choosing $j - t$ additional vertices bounds the $j$-th summand by
\[
  \lambda k^t \left[\frac{k^2}{n - k}\, r^{(\binom{j}{t} - 1)/(j - t)}\right]^{j - t}.
\]
By convexity of $j \mapsto \binom{j}{t}$, the chord slope $(\binom{j}{t} - 1)/(j - t)$ is nondecreasing in $j$ and attains at $\lfloor k/2 \rfloor$ the value $(2^{1-t} + o(1))\log_r n$. For $\lfloor k/2 \rfloor < j \le k - 1$, bound the $j$-th summand by
\[
  \left[k n\, r^{-(m - \binom{j}{t})/(k - j)}\right]^{k - j}.
\]
Again by convexity of $j \mapsto \binom{j}{t}$, the chord slope $(m - \binom{j}{t})/(k - j)$ is nondecreasing in $j$, so for $j > k/2$ it is at least its value at $\lfloor k/2 \rfloor$, namely $(2(1 - 2^{-t}) + o(1))\log_r n$. Both bracketed bases are therefore $n^{-(1 - 2^{1-t}) + o(1)} = \exp(-(1 - 2^{1-t} - o(1))\log r \cdot k^{t-1}/t!)$. Summing the at most $k$ terms yields $J \le \exp(-c m^\rho)$ for large $k$, where (since $m^\rho \le k^{t-1}/(t!)^{(t-1)/t}$) any fixed $0 < c < (1 - 2^{1-t})\log r \cdot (t!)^{-1/t}$ works---for instance $c = (\log 2 / 4)(t!)^{-1/t}$, depending only on $t$. Applying Theorem~C yields the counting bound, and specializing to constant words gives $R_r^{(t)}(k) > n$.
\end{proof}

\subsection{Ramsey literature context and effective range}

We make \textbf{no} best-known claim for the existence consequence $R_r^{(t)}(k) > n$ in any regime; the new content of Corollary~D is the sharp-exponent counting bound $\exp(-(1+o(1))\mu)$ for arbitrary matchings of forbidden words on the ordinary independent colouring space (for $r \ge 3$ or $t \ge 3$, and with doubled load for $t = 2, r = 2$ relative to~\cite{LS26}). For existence alone, comparing $n$ with the symmetric Lov\'asz Local Lemma threshold $n_{\mathrm{LLL}}$ shows $n / n_{\mathrm{LLL}} = (e m \Lambda)^{1/(k-t)}(1 + o(1)) = 1 + O_t(\log k / k)$, matching the local-lemma scale to first order:
\begin{itemize}[leftmargin=2em]
  \item \emph{$t = 2, r = 2$ (diagonal graphs):} Corollary~D gives $n = (1 + o(1))(\sqrt{2}/e) k 2^{k/2}$, matching the classical leading term of Spencer~\cite{Spe75,Spe77} (twice the first-moment bound of Erd\H{o}s~\cite{Erd47}), with second-order expansion $n / L_k = k + \frac{1}{2}\log k + \frac{1}{2}\log(2\pi) - 2 + \log\Lambda + o(1)$ where $L_k = (\sqrt{2}/e)2^{k/2}$. This matches the $\frac{1}{2}$ second-order coefficient of Gu~\cite{Gu26} (unrefereed) and is weaker at second order than the unrefereed $\frac{5}{6}$ coefficient claimed by Lu~\cite{Lu26} (using a signed-norm space rather than the independent colouring space) and than the unrefereed bound claimed in \texttt{loglog.tex} of~\cite{LS26}, namely $R(k,k)/L_k > k + \frac{5}{6}\log k + \frac{1}{3}\log\log k - C$ for an absolute constant $C$ and all large $k$ (also using Lu's construction).
  \item \emph{$t = 2, r \ge 3$ (multicolour graphs):} Corollary~D gives $n = r^{(1/2 + o(1))k}$, exponentially weaker than the breakthroughs of Conlon and Ferber~\cite{CF21}, Wigderson~\cite{Wig21}, and Sawin~\cite{Saw22}, as well as the recent improvements of Campos and Pohoata~\cite{CP26} and Attwa, L\'opez Vidal, and Morris~\cite{ALVM26}.
  \item \emph{$t = 3, r = 2$:} Corollary~D gives $n = 2^{(1/6 + o(1))k^2}$, matching the order of the classical Erd\H{o}s--Hajnal--Rado random bound~\cite{EHR65} (still the best known order), exceeding the first-moment bound by $2^{\Theta(k)}$ and symmetric LLL by $1 + O(\log k / k)$.
  \item \emph{$t = 3, r = 3$:} Far weaker than the superexponential bound $2^{k^{c\log k}}$ of Conlon, Fox, and Sudakov~\cite{CFS10}.
  \item \emph{$t = 3, r \ge 4$ and $t \ge 4$ (all $r \ge 2$):} Far weaker than the double-exponential and tower-type bounds obtained via the Erd\H{o}s--Hajnal stepping-up lemma~\cite{EHR65,EH72} and its sharpened version by Conlon, Fox, and Sudakov~\cite{CFS13}.
\end{itemize}

On the counting side, the general hypergraph colouring framework of Wanless and Wood~\cite{WW22} establishes exponentially many colourings at local-lemma loads, whereas Corollary~D yields the sharp worst-case fraction $\exp(-(1+o(1))\mu)$ at loads asymptotic to $(t-1)\log k$. Finally, as noted in Table~\ref{tab:onsets}, Corollary~D is purely asymptotic: the first integer values of $\log k$ (from 3 upward) at which $\Lambda > 0$ are $4{,}168$ ($t=2$), $1{,}886$ ($t=3$), and $1{,}179$ ($t=4$).

\appendix

\section{Companion finite computational checks}

A companion pure-standard-library Python suite (\texttt{code/}) accompanies this manuscript and cross-checks exact finite identities on small instances using paired independent implementations. Because the asymptotic hypotheses of Theorems~A, B, C, G and Corollary~D only become non-vacuous at the onset scales in Table~\ref{tab:onsets}, these scripts serve exclusively as finite algebraic sanity checks and witness-pinning integrity controls; they do \textbf{not} computationally verify any asymptotic theorem or the analytic proof steps in Sections~\ref{sec:binary}--\ref{sec:ramsey}.

\begin{table}[ht]
\centering
\caption{Mapping of companion finite-check modules to manuscript sections.}
\begin{tabular}{@{}llp{0.58\textwidth}@{}}
\toprule
Module & Sections & Exact finite quantities checked \\
\midrule
\texttt{tree\_a/b/verify} & \S\S\ref{sec:binary}, \ref{sec:reverse} & Three small two-round binary clause trees (balanced rates, simultaneous vetoes, deleted-branch couplings, prime-factor log-ratio and flag-entropy coefficients). \\
\texttt{mask\_a/b/verify} & \S\S\ref{sec:schemes}, \ref{sec:exclusions} & Exhaustive small-hypergraph ($m=b+1$) two-tier masking, directed codegree, and convexity checks; exact list inflation $(1+1/d)^{\text{mask}}$; plus legacy coarser conflict-moment check supplemented by $m \ge b+3$ Scheme~B stress checks. \\
\texttt{gain\_a/b/verify} & \S\S\ref{sec:wlll}, \ref{sec:caps}, \ref{sec:ramsey} & Exact Lemma~\ref{lem:wlll} partition ratios (7-bit, 3-group system); greedy-matching inflation on 4-site graphs over ternary draws; exact overlap sums $r^m J$ on small cliques. \\
\texttt{cap\_a/b/verify} & \S\S\ref{sec:caps}, \ref{sec:boundaries} & Conditional disjoint-tuple star charges with shared inputs ($N_v$ analogue) and exact symbolic monomial exponents for the 13 uniform scaling ratios in Theorem~G. \\
\bottomrule
\end{tabular}
\end{table}

\end{document}